\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Freeness of the square root of the inverse different},pdfauthor={}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\Ocal}{\mathcal O}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Dcal}{\mathfrak D}
\newcommand{\mfr}{\mathfrak m}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\Det}{\operatorname{Det}}
\DeclareMathOperator{\logdet}{logdet}
\newcommand{\Nrd}{\operatorname{Nrd}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Def}{\operatorname{Def}}
\newcommand{\rec}{\operatorname{rec}}
\newcommand{\Conj}{\operatorname{Conj}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\eps}{\varepsilon}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\ur}{\mathrm{ur}}
\newcommand{\one}{\mathbf 1}
\newcommand{\AH}{\operatorname{AH}}
\newcommand{\psit}{\psi_{2,*}}
\setlist{itemsep=3pt,topsep=6pt}
\title{\bfseries Freeness of the square root of the inverse different}
\author{}
\date{24 November 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $L/K$ be a weakly ramified Galois extension of number fields of odd degree,
with group $G$, and let $\Acal_{L/K}$ be the square root of its inverse different.
We prove that $\Acal_{L/K}\simeq\Z[G]^{[K:\Q]}$.
\end{abstract}

\section{Introduction}

Let $L/K$ be a finite Galois extension of number fields with group $G$ of odd
order.  Hilbert's formula for the different shows that there is a unique
fractional $\Ocal_L$-ideal $\Acal_{L/K}$ satisfying
\[
                         \Acal_{L/K}^{\,2}=\Dcal_{L/K}^{-1}.
\]
This ideal is stable under $G$ and is self-dual for the relative trace form.
The extension is called weakly ramified if its second lower ramification group
at every finite place is trivial.  Erez proved that $\Acal_{L/K}$ is locally
free over $\Ocal_K[G]$ if and only if $L/K$ is weakly ramified
\cite[Theorem 1]{Erez}.  Under this hypothesis, restriction of scalars gives a
locally free $\Z[G]$-module of rank $[K:\Q]$.  Write
$[\Acal_{L/K}]$ for its class in the locally free class group
$\Cl(\Z[G])$.

The study of this class follows the methods developed by Fr\"ohlich and Taylor
for rings of integers in tame extensions.  Fr\"ohlich's Hom-description
expresses locally free classes by character functions with idelic values;
normal-basis resolvents and Galois--Gauss sums provide the arithmetic
representatives \cite{Frohlich}.  For tame Galois extensions, Taylor's proof
of Fr\"ohlich's conjecture identifies the class of the ring of integers with the class defined by
symplectic Artin root numbers, which vanishes for groups of odd order
\cite{Taylor81}.  Erez adapted these methods to $\Acal_{L/K}$.  Besides the
local criterion, he proved that, in every odd-degree weakly ramified
extension, its scalar extension to a maximal $\Z$-order in $\Q[G]$ containing
$\Z[G]$ is free \cite[Theorem 2]{Erez}.  Thus its class lies in the kernel
of extension to a maximal order.  He also proved its freeness over $\Z[G]$
for every odd-degree tame extension of number fields
\cite[Theorem 3]{Erez}.  Erez and Taylor subsequently described the associated
hermitian structures in the tame case by Galois--Gauss sums twisted by the
second Adams operation \cite{ErezTaylor}.

For weakly ramified extensions of $\Q$, Vinatier proved freeness when every
decomposition group at a wildly ramified place is abelian
\cite[Th\'eor\`eme 1.2]{Vin01}.  In \cite[p.~395]{Vin03} he conjectured
freeness for all odd-degree weakly ramified Galois extensions of $\Q$.
The same paper gives an annihilation result: if $L/\Q$ is a weakly ramified
Galois $p$-extension and $e$ is its ramification index at the odd prime $p$,
then $e[\Acal_{L/\Q}]=0$ \cite[Th\'eor\`eme 1]{Vin03}.
For $p=3$, he later obtained the uniform bound
$3[\Acal_{L/\Q}]=0$ \cite[Theorem 1]{Vin05}.
The trace form has its own obstructions: Vinatier also exhibited examples
with a free underlying module whose trace lattice is not isometric to the
standard lattice \cite[Th\'eor\`eme 2]{Vin03}.

For odd-degree weakly ramified Galois extensions over an arbitrary number
field $K$, Pickett and Vinatier proved freeness over $\Z[G]$ under three conditions
at each wildly ramified place $v$ of $K$: a decomposition
group $D_v$ is abelian, its inertia subgroup $I_v$ is cyclic, and
$K_v/\Q_p$ is unramified, where $p$ is the residue characteristic
\cite[Theorem 1]{PV}.  Their proof computes the norm-resolvents of explicit
local generators and compares them with modified Gauss sums involving the
second Adams operation \cite[Theorem 2]{PV}.
The construction of local generators was developed further by Johnston
and by Pickett--Thomas.  For every weakly ramified Galois extension $F/E$
of $p$-adic fields, Johnston constructs a free generator of $\mfr_F^n$ whenever
$n\equiv1\pmod{|D_1|}$, with $D_1$ the wild inertia group; in odd degree
this includes $\Acal_{F/E}$ \cite[Theorem 1.1]{Johnston}.
Using Lubin--Tate formal group exponentials, Pickett and Thomas construct
explicit generators of $\Acal_{F/E}$ for abelian, totally, weakly and wildly
ramified extensions of an arbitrary finite extension of $\Q_p$, with $p$
odd \cite{PT}.  The global class calculation further requires control of
norm-resolvents and their comparison with Gauss sums.

Bley, Burns, and Hahn introduced a canonical arithmetic class $a_{L/K}$
in relative algebraic $K$-theory, together with a twisted unramified class
$c_{L/K}$.  The class $a_{L/K}$ maps to $[\Acal_{L/K}]$ and decomposes
as a sum of classes induced from the completions
\cite[Theorems 5.2 and 7.6]{BBH}.  Their Proposition~9.7 makes the general
freeness conjecture equivalent to the vanishing of the class-group image of
$a_{F/E}$ for every odd-degree weakly ramified local extension $F/E$.
They also proved freeness for nonabelian families.  Their Theorem~10.1
covers all odd-degree weakly ramified $L/K$ for which each wild place
satisfies $K_v=\Q_3$ and $|D_v|\mid27$; in particular, it covers every
weakly ramified nonabelian extension of $\Q$ of degree $27$.
Their Theorem~10.5 proves freeness when each wild place satisfies
$K_v=\Q_7$, $|D_v|=63$, and $D_v/C_v\simeq C_3\times C_3$, where
$C_v$ is the Sylow $7$-subgroup \cite{BBH}.

Kuang obtained further annihilation results for the relative classes.
For a weakly and wildly ramified Galois $p$-extension $L/K$, with $p$ odd
and unramified in $K$, he proved
\[
 \frac{n(L/K)}p\,a_{L/K}=\frac{n(L/K)}p\,c_{L/K}=0
 \quad\text{in }K_0(\Z[G],\Q[G]),
\]
where $n(L/K)$ is the largest order of a decomposition group at a wild
place \cite[Theorem 1.3]{Kuang}.
In a separate paper, he extended the relative constructions to weakly
ramified extensions for which the square root exists, allowing even degree.
He proved $a_{L/K}=c_{L/K}$ in $K_0(\Z[G],\Q^c[G])$ when every wild
place has odd residue characteristic and satisfies the three hypotheses
of Pickett--Vinatier \cite{KuangActa}.

The formulation of Vinatier's freeness conjecture over an arbitrary number
field was already discussed by Caputo and Vinatier
\cite[\S1.2]{CV}.  It appears in the equivalent conditions of
\cite[Proposition 9.7]{BBH} and is stated as
\cite[Conjecture 1.2]{ABCK}.  We prove this general form of the conjecture.

\begin{theorem}\label{thm:main}
Let $L/K$ be a finite Galois extension of number fields of odd degree, let
$G=\Gal(L/K)$, and suppose that every second lower ramification group is
trivial.  Then the square root of the inverse different satisfies
\[
             \Acal_{L/K}\simeq \Z[G]^{[K:\Q]}.
\]
\end{theorem}

The proof uses the decomposition theorem of Bley--Burns--Hahn to reduce
the assertion to $\cl(a_{F/E})=0$ for local extensions.  We first show that
the twisted unramified term has zero image in the locally free class group.
We then combine explicit generators for maximal weak elementary abelian
extensions with finite-field resolvent calculations and an Artin--Hasse
identity.  These give integral absolute logarithms in the presence of an
arbitrary cyclic unramified quotient.  The image theorem for the integral
group logarithm, together with a first-moment calculation, gives local
class vanishing for $p$-groups.  A conductor correction treats tame inertia, and Swan's
restriction theorem completes the local argument.  Odd-order cancellation
then gives the asserted freeness.

Section~\ref{sec:framework} recalls the relative classes and determinant
conventions.  Sections~\ref{sec:finitefield}--\ref{sec:semilinear} contain
the integral local calculations.  Their applications to pure wild inertia
and to hyperelementary groups occupy
Sections~\ref{sec:rationality}--\ref{sec:tame-vanishing}.
Theorem~\ref{thm:main} is proved in Section~\ref{sec:conclusion}.

\subsection{Notation and conventions}

We fix algebraic closures $\Q^c\subset\C$ and $\Q_p^c$, and compatible
embeddings whenever global and local characters are compared.  For a local
field $E\subset\Q_p^c$, put $\Omega_E=\Gal(\Q_p^c/E)$; for a number
field $K$, let $\Ocal_K$ denote its ring of integers.
For a local field, the superscripts $\ur$
and $\ab$ denote its maximal unramified and maximal abelian extensions.
We write $\mu_n$ for the group of $n$-th roots of unity, and
$\zeta_n=\exp(2\pi i/n)\in\Q^c$, using its image under the fixed
embeddings in local formulas.  We write $C_n$ for a cyclic group of
order $n$ and $D^{\ab}=D/[D,D]$ for the abelianization of a group.

For a local field $E/\Q_p$, let $\Ocal_E$ be its valuation ring,
$\mfr_E$ its maximal ideal, $k_E=\Ocal_E/\mfr_E$ its residue
field, and $v_E$ the valuation normalized by $v_E(\pi_E)=1$ for a
uniformizer $\pi_E$.  Put
\[
 e_E=v_E(p),\qquad d_E=v_E(\Dcal_{E/\Q_p}),\qquad
 U_E^r=1+\mfr_E^r\quad(r\ge1).
\]
The normalization $v(p)=1$ will be specified when used.  We denote field
trace and norm by $\Tr_{F/E}$ and $\Nm_{F/E}$.  A principal unit means an
element of $U_E^1$, or its counterpart in a finite coefficient extension.
On principal units we use the $p$-adic logarithm
$\log(1+x)=\sum_{n\ge1}(-1)^{n+1}x^n/n$.

For a weakly ramified local Galois extension $F/E$, write
\[
 D=\Gal(F/E),\qquad I=D_0,\qquad P=D_1,
\]
where $D_i$ denotes the $i$-th lower ramification group.  If $P\ne1$,
then $p$ is odd in the extensions considered here, $P$ is elementary
abelian, $I/P$ is cyclic of order prime to $p$, and $D/I$ is cyclic.
For a complement $T$ of $P$ in $I$, every nonidentity element of $T$
acts freely on $P\setminus\{1\}$.  Indeed, the first ramification
coefficient embeds $D_1/D_2$ in the additive residue field, and
conjugation by $t\in T$ acts through its faithful tame character.
We use the ramification and trace-ideal formulas of
\cite[Chapters III--IV]{Serre}.

For a finite group $D$, let $\Irr(D)$ be its irreducible characters over
the chosen algebraic closure and $R_D$ its group of virtual characters.
If $\chi$ is a character, $V_\chi$ denotes a representation affording it,
$\bar\chi(g)=\chi(g^{-1})$ its contragredient, and
$\chi^\omega(g)=\omega(\chi(g))$ its Galois conjugate.
We write $\one$ for the trivial character and $\Ind$ and $\Res$ for
character induction and restriction.  For an abelian group $B$, write
$B^\vee$ for its group of linear characters.
The center of an algebra $A$ is denoted by $\zeta(A)$.
For a coefficient ring $R$, let
\[
 \eps:R[D]\longrightarrow R,\quad \sum_g a_gg\longmapsto\sum_g a_g,
 \qquad I_{R[D]}=\ker\eps.
\]
Thus $I_{R[D]}$ is an augmentation ideal; the letter $I$ alone denotes
inertia unless a different local convention is explicitly introduced.
For a subgroup $J\le D$, put $e_J=|J|^{-1}\sum_{j\in J}j$.

For an invertible group-algebra element $u$, define
$\Det_\chi(u)=\det(\rho_\chi(u))$, where $\rho_\chi$ affords $\chi$.
Its restriction to $D$ factors through $D^{\ab}$.  Evaluation on an
element of $D^{\ab}$ means evaluation on any lift to $D$; the result
is independent of the lift.  Determinant functions are extended
multiplicatively to $R_D$.
The group-ring resolvent and its character value are
\[
 r_D(a)=\sum_{g\in D}g(a)g^{-1},\qquad
 (a\mid\chi)=\Det_\chi(r_D(a)).
\]
If $\tau$ runs through chosen lifts of the embeddings $E\hookrightarrow
\Q_p^c$, the absolute norm of a determinant function $h$ is
\[
 (\Nm_{E/\Q_p}h)(\chi)
       =\prod_\tau\tau\bigl(h(\chi^{\tau^{-1}})\bigr).
\]
In particular,
$\Nm_{E/\Q_p}(a\mid\chi)=\prod_\tau\Det_\chi(\tau(r_D(a)))$.
This is a product of scalar determinants, also when $D$ is nonabelian.
For additive group labels, the involution $[a]\mapsto[-a]$ relates
resolvents with plus and inverse indices.

Local reciprocity is normalized so that a uniformizer maps to arithmetic
Frobenius.  We write $\rec_E:E^\times\to\Gal(E^{\ab}/E)$ for this map
and use the same notation for its projection to an abelian Galois quotient.
Evaluation of a linear character on an element of $E^\times$ is understood
through reciprocity.  In this convention a $p$-adic unit $u$ acts on
$p$-power roots of unity by exponent $u^{-1}$.  The cyclotomic character
$\kappa:\Omega_{\Q_p}\to\Z_p^\times$ is defined by
$\omega(\zeta)=\zeta^{\kappa(\omega)}$ for all such roots.

\section{Relative classes and determinant functions}\label{sec:framework}

\subsection{Relative boundaries and determinant functions}

For an inclusion of orders or semisimple algebras $A\subset B$, we use
the relative group $K_0(A,B)$ in its description by triples
$(M,\xi,N)$, where $M,N$ are finite projective $A$-modules and
$\xi:B\otimes_A M\simeq B\otimes_A N$ is an isomorphism.
Here $K_1$ denotes the algebraic $K_1$-group.  The localization sequence
provides a boundary map from $K_1(B)$, denoted $\partial_p$ for
$A=\Z_p[D]$ and $B=\Q_p[D]$.
For group rings over $\Z$ one has
\[
 K_0(\Z[D],\Q[D])=\bigoplus_\ell
 K_0(\Z_\ell[D],\Q_\ell[D]),
\]
where $\ell$ runs through the rational primes.
We write $\Cl(\Z[D])$ for the locally free class group, with additive
notation.  If $M$ is locally free of rank $r$, $[M]$ denotes its stable
class relative to the free module $\Z[D]^r$.
Let $\cl$ be the natural map from the relative
group to this class group.  For a local class, this notation includes its
insertion into the corresponding rational-prime summand.  The boundary of
an element of $K_1(\Q[D])$ has zero image under $\cl$.

For an odd-order group, the standard reduced-norm isomorphisms identify
$K_1(\Q[D])$ with $\zeta(\Q[D])^\times$, and similarly over $\Q_p$;
the global image is given by the Hasse--Schilling--Maass theorem
\cite[Section 2A1]{BBH}.  Write
\[
 \delta_{p,D}:\zeta(\Q_p[D])^\times
       \longrightarrow K_0(\Z_p[D],\Q_p[D])
\]
for inverse reduced norm followed by the relative boundary.  A central
tuple over $\Q_p^c$ has the analogous boundary in
$K_0(\Z_p[D],\Q_p^c[D])$; we use the same symbol for that
extension, and for its coefficient extension after $j^t$.
This extended boundary will be used in \eqref{eq:actual-comparison}.
A central
tuple $f=(f(\chi))_{\chi\in\Irr(D)}$ is rational if
\begin{equation}\label{eq:rational-tuple}
       \omega(f(\chi))=f(\chi^\omega)
       \quad(\omega\in\Gal(\Q_p^c/\Q_p)).
\end{equation}
We extend such functions multiplicatively to the character ring.
For $u\in\Q_p[D]^\times$, $\Det(u)(\chi)$ is the determinant in a
representation of character $\chi$.  The kernel of $\delta_{p,D}$ is
$\Det(\Z_p[D]^\times)$; the use of units instead of matrices is valid
for these semilocal group rings.  A rational relative class is torsion
if and only if its reduced-norm representative has valuation zero in
every simple central component.  These are the usual determinant
descriptions of relative $K_0$; see \cite[Sections 2A1--2A3]{BBH}.

Restriction of a determinant function from $D$ to $H$ evaluates it on
$\Ind_H^D\theta$, and induction evaluates a function for $H$ on
$\Res_H^D\chi$.  Hence
\begin{equation}\label{eq:indres}
 (\Ind_H^D\Res_H^D f)(\chi)
       =f\bigl(\Ind_H^D\Res_H^D\chi\bigr).
\end{equation}
We will use this identity to obtain integral annihilators of local classes.

\subsection{The arithmetic classes}

We recall the properties of the arithmetic classes that enter the proof.

\begin{proposition}[Bley--Burns--Hahn]\label{ext:bbh}
For weakly ramified odd-degree extensions there are classes $a_{L/K}$
globally and $a_{F/E}$ locally with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $a_{L/K}$ is a torsion element of
$K_0(\Z[G],\Q[G])$ and
$\cl(a_{L/K})=[\Acal_{L/K}]$; see
\cite[Theorem 5.2]{BBH}.  The local class is rational by
\cite[Proposition 7.1]{BBH}.
\item The global classes commute with subgroup restriction and normal
quotient coinflation; see \cite[Theorem 6.1]{BBH}.
\item They have the local decomposition
\[
 a_{L/K}=\sum_p\sum_{v\mid p}\Ind_{G_w}^G a_{L_w/K_v},
\]
where $v$ runs through the places of $K$ above $p$, $w$ is a chosen place
of $L$ above $v$, and $G_w$ is its decomposition group;
see \cite[Theorem 7.6]{BBH}.
\item If $F/E$ is tame, $a_{F/E}=c_{F/E}=0$;
see \cite[Theorem 8.1 and Remark 7.5]{BBH}.  In general
\begin{equation}\label{eq:c-definition}
 c_{F/E}=\delta_{p,D}(\lambda_I),\qquad
 \lambda_I=1-e_I+\sigma^{-1}e_I,
\end{equation}
where $\sigma$ lifts arithmetic Frobenius in $D/I$.
\item Extension of coefficients to the integers $\Ocal_p^t$ of the
maximal tamely ramified extension of $\Q_p$ is injective on rational
relative $K_0$:
\begin{equation}\label{eq:taylor}
 j^t:K_0(\Z_p[D],\Q_p[D])
      \longrightarrow K_0(\Ocal_p^t[D],\Q_p^c[D]).
\end{equation}
This is Taylor's determinant fixed-point theorem
\cite[Chapter 8, Theorem 1.1]{Taylor}, as recalled in
\cite[equation (7.8)]{BBH}.
\item Any prescribed wildly and weakly ramified local extension of
odd degree can be realized as the completion of a global extension
with the same group, a unique
wild place, and full decomposition group there.  The global base can be
chosen with that completion and with its roots of unity prime to the
group order.  This is the construction in
\cite[Theorem 9.1, proof, and Proposition 9.7]{BBH}.
\item A global class $[\Acal_{L/K}]$ vanishes if and only if
$\Acal_{L/K}$ is free over $\Z[G]$; see
\cite[Lemma 9.8]{BBH}, using odd-order cancellation.
\end{enumerate}
\end{proposition}

For a tame local extension, (iv) gives the zero class.  For a wild
local extension, the torsion assertion follows from (i), (iii), and (vi).
For later use set
\begin{equation}\label{eq:x-definition}
             x(F/E)=\cl(a_{F/E})\in\Cl(\Z[D]).
\end{equation}

\begin{lemma}[Local functoriality]\label{lem:local-functoriality}
Let $\Res_H^D$ denote restriction to a subgroup and $\Def_{D/N}^D$
coinflation to a normal quotient.
For $H\le D$,
$\Res_H^D a_{F/E}=a_{F/F^H}$.  For $N\triangleleft D$,
$\Def_{D/N}^D a_{F/E}=a_{F^N/E}$.  The same identities hold for $x$.
\end{lemma}
\begin{proof}
If $F/E$ is tame, its subgroup and quotient extensions are tame,
so both identities follow from Proposition~\ref{ext:bbh}(iv).
Otherwise use the realization in Proposition~\ref{ext:bbh}(vi).  Its unique
place above the prescribed wild place has decomposition group $D$.
Every intermediate field therefore has one place above that base place,
with completion the corresponding fixed local field.  Apply the global
functoriality in (ii), and then the local decomposition in (iii).
Every other local term is tame and vanishes by (iv).  There is exactly
one term at the prescribed place, so no multiplicity occurs.
The relative maps commute with $\cl$.
\end{proof}

\subsection{Normal bases and Gauss sums}

Let $V_\chi^I$ denote the subspace fixed by inertia, and let $\sigma\in D$
lift arithmetic Frobenius in $D/I$.  For $\chi\in\Irr(D)$ put
\[
 y_1(\chi)=(-1)^{\dim V_\chi^I}
       \det(\sigma\mid V_\chi^I),\qquad
 \tau'_E(\chi)=\tau_E(\chi)y_1(\chi)^{-1},\qquad
 q'(\chi)=\frac{\tau'_E(\chi)}{\tau'_E(\psi_2\chi)}.
\]
Here $\tau_E$ is the local Galois--Gauss sum with the conventions of
\cite[Section 4A and Remark 4.6]{BBH}, extended multiplicatively to
$R_D$, and $\psi_2\chi(g)=\chi(g^2)$.
Odd order makes $\psi_2$ a permutation of irreducible characters.
Choose a $\Z_p$-basis $b_1,\ldots,b_d$ of $\Ocal_E$, with $d=[E:\Q_p]$,
and an ordering $\tau_1,\ldots,\tau_d$ of the embeddings of $E$ in $\Q_p^c$.
Set $\delta_E=\det(\tau_i(b_j))_{i,j}$ and
$\tau_{E/\Q_p}=\tau_{\Q_p}(\Ind_{\Omega_E}^{\Omega_{\Q_p}}\one)$,
the Gauss sum of the permutation character on these embeddings.
If $b$ is an $\Ocal_E[D]$-basis of $\Acal_{F/E}$, the formula
at the beginning of the proof of \cite[Theorem 8.1, p.~119]{BBH} gives
\begin{equation}\label{eq:actual-comparison}
 j^t(a_{F/E})=
 j^t\delta_{p,D}\left(
 \left(\frac{\delta_E}{\tau_{E/\Q_p}}\right)^{\chi(1)}
 \Nm_{E/\Q_p}(b\mid\chi)\,q'(\chi)
 \right)_\chi .
\end{equation}
Breuning's separate unramified relative term is killed by $j^t$.
The scalar $\delta_E/\tau_{E/\Q_p}$ is an
$\Ocal_p^t$-unit for every finite $E/\Q_p$: this is the $x_1$ term in
the tame branch of that proof, pp.~119--120, applied to the trivial
tame group.  Its $\chi(1)$-power is the determinant of a scalar unit
in the integral group ring.  Thus this scalar can always be removed
after $j^t$.  This comparison holds for arbitrary weakly ramified $F/E$.
We apply \eqref{eq:taylor} after proving the rationality of each
representative to which it is applied.

\subsection{Duality, the principal center, and integral logarithms}

For determinant functions let $f^*(\chi)=f(\bar\chi)$.  This induces an
involution $*$ on the class group.

\begin{lemma}[Arithmetic duality]\label{lem:selfdual}
For every odd-degree weak local extension,
\[                         x(F/E)=-x(F/E)^*. \]
\end{lemma}
\begin{proof}
For a tame extension the class is zero, so assume $F/E$ is wild.
If $M$ is locally free of rank $r$ over $\Ocal_K[G]$ and $J$ is an
invertible $\Ocal_K$-ideal, then
$[JM]=[M]$ in $\Cl(\Z[G])$.  To see this directly, choose local
generators $j_v$ of $J$.  On a $\chi$-component the ratio of determinant
representatives is
\[
       \prod_{v\mid p}\Nm_{K_v/\Q_p}(j_v)^{r\chi(1)}.
\]
Write $c_p=\prod_{v\mid p}\Nm(j_v)$.  These are the determinants of
the scalar id\`ele $(c_p^r)_p$.  A rational id\`ele is a positive
rational scalar times local $\Z_p$-units: choose the rational scalar
with its finitely many prescribed valuations.  Therefore its class
vanishes.  This is also the base-ideal calculation in
\cite[Lemma 6.7]{BBH}; the rank-$r$ scalar is $c_p^r$.

The absolute trace dual of $\Acal_{L/K}$ is
$\Acal_{L/K}\Dcal_{K/\Q}^{-1}$, since its relative trace dual is
itself.  The preceding calculation identifies their $\Z[G]$-classes.
Contragredient duality changes a determinant representative into
$f(\bar\chi)^{-1}$, so
$[\Acal_{L/K}]=-[\Acal_{L/K}]^*$.
Realize $F/E$ with one wild place as above.  The local decomposition
identifies its $x(F/E)$ with this global square-root class, proving
the assertion.
\end{proof}

\begin{lemma}[The image of the principal center]\label{lem:pro-p}
The image in $\Cl(\Z[D])$ of the group of rational central tuples
whose character coordinates are principal $p$-adic units is a finite
$p$-group.
\end{lemma}
\begin{proof}
The principal unit group of the center of $\Q_p[D]$ is a finite
product of pro-$p$ groups.  Its map to the finite locally free class
group has open kernel.  Here is an explicit verification of the
last assertion.  Fix a maximal order $\mathcal M$ containing
$\Z_p[D]$, and choose $c\ge1$ with $p^c\mathcal M\subseteq\Z_p[D]$.
For a sufficiently deep central tuple $z$, set
\[
       b_\chi=\exp\bigl(\log(z_\chi)/\chi(1)\bigr).
\]
Choose the depth larger than the convergence bound and all
$v_p(\chi(1))$, so that $b\in1+p^c\mathcal M$ and is central.
Writing $b=1+h$, the inverse series
$\sum_{n\ge0}(-h)^n$ converges in $1+p^c\mathcal M\subseteq\Z_p[D]$.
Thus $b$ is a unit of $\Z_p[D]$, and $\Nrd(b)_\chi=b_\chi^{\chi(1)}
=z_\chi$.  Hence these sufficiently deep tuples have zero relative
boundary.  The finite continuous image of a pro-$p$ group is a
$p$-group.
\end{proof}

Let $\Conj(D)$ be the set of conjugacy classes of $D$.  For a commutative
coefficient ring $R$, let $R[\Conj(D)]$ be the free $R$-module with that
set as basis.  Define the $R$-linear map
$\phi_D:R[D]\longrightarrow R[\Conj(D)]$ by sending a group
element to its conjugacy class, and put $\Psi([g])=[g^p]$.
The augmentation on this class space sends each $[g]$ to $1$.
For $R=\Q_p$, character evaluation identifies this vector space with rational additive
character functions.  In particular,
$\chi(\phi_D\log u)=\log\Det_\chi(u)$ whenever the logarithms are
defined.

\begin{theorem}[Chinburg--Pappas--Taylor]\label{ext:cpt}
Let $D$ be a finite $p$-group, $p$ odd, and let
$I_D=\ker(\Z_p[D]\xrightarrow{\eps}\Z_p)$.  For the identity
Frobenius lift on $\Z_p$, the integral group logarithm is
\[
 \mathcal L(u)=(p-\Psi)\phi_D(\log u),
       \qquad u\in1+I_D.
\]
Then
\begin{equation}\label{eq:cpt-image}
         \mathcal L(1+I_D^2)=p\phi_D(I_D^2).
\end{equation}
This is \cite[Proposition 3.11]{CPT}; its hypotheses include the
complete torsion-free coefficient ring with a Frobenius lift, here
$\Z_p$.
\end{theorem}

Finally, we use Swan's integral restriction theorem in the following
form:
\begin{theorem}[Swan]\label{ext:swan}
For a finite group $D$, restriction to its hyperelementary subgroups
for all rational primes is jointly injective on
$\widetilde K_0(\Z[D])$, and hence on $\Cl(\Z[D])$.
Here $\widetilde K_0$ is the reduced projective class group.
A group is $\ell$-hyperelementary if it has a normal cyclic subgroup
of order prime to $\ell$ with $\ell$-group quotient.
See \cite{Swan} and \cite[Theorem 2.7]{DavisMilgram}.
\end{theorem}
\section{The class of the twisted unramified term}\label{sec:morita}

\begin{proposition}\label{prop:c-zero}
Let $D$ be finite with normal subgroups $P\le I$ such that $P$ is an
abelian $p$-group, $I/P$ is cyclic of order prime to $p$, and $D/I$
is cyclic.  Suppose a complement $T$ of $P$ in $I$ acts freely on
$P\setminus\{1\}$.  For a lift $\sigma$ of a generator of $D/I$,
put $\lambda_I=1-e_I+\sigma^{-1}e_I$.  The $p$-supported ordinary
relative boundary of $[\lambda_I]\in K_1(\Q_p[D])$ has zero image in
$\Cl(\Z[D])$.
Consequently $\cl(c_{F/E})=0$ for every odd-degree weak local
extension.
\end{proposition}
\begin{proof}
The element $\lambda_I$ is independent of the lift, is central, and
has inverse $1-e_I+\sigma e_I$.  If $P=1$, then $e_I\in\Z_p[D]$
and the relative boundary is zero.  If $P\ne1$ and $T=1$, then
$I=P$ and $\lambda_I\in\Z[1/p][D]^\times$.  Its only possible
nonzero local boundary is therefore at $p$, making that boundary
global and proving its class vanishes.

Assume now $T\ne1$, and put $H=N_D(T)$.  Conjugacy of complements
in $I$, by Schur--Zassenhaus, shows that every $dTd^{-1}$ is conjugate
to $T$ by an element of $P$.  Hence $D=PH$.  If $x\in P\cap H$, then
$[x,t]\in P\cap T=1$ for all $t\in T$.  Freeness of the action
gives $P\cap H=C_P(T)=1$.  Thus
\[
 D=P\rtimes H,\qquad T\triangleleft H,\qquad H\cap I=T,
 \qquad F_0:=H/T\simeq D/I.
\]
Choose $\sigma\in H$ lifting the specified generator of $F_0$.

Put $R=\Z[1/p]$ and
\[
       B=(1-e_P)R[P],\qquad C=B^T.
\]
The commutative $R$-algebra $B$ is finite \`etale.  Its geometric
points are the nontrivial characters of $P$.  If $t\ne1$ fixes
such a character, that character is trivial on $(t-1)P=P$, a
contradiction.  Thus $T$ acts freely on every geometric fiber.
The map $\Spec B\to\Spec C$ is a finite \`etale $T$-torsor:
after a faithfully flat strictly henselian extension, $B$ is a
product of copies of the base, $T$ permutes the factors freely,
and $C$ is the product indexed by its orbits.  In particular the
canonical map
\[
 B\otimes_C B\longrightarrow\prod_{t\in T}B,
       \qquad b\otimes b'\longmapsto (b\,t(b'))_t
\]
is an isomorphism over $R$, including at its residue primes dividing
$|T|$.

Form the skew group rings
\[
       A=B\mathbin{\#}H=(1-e_P)R[D],
       \qquad A'=C\mathbin{\#}F_0.
\]
In a skew group ring, multiplication is given by
$(b[h])(b'[h'])=b\,h(b')[hh']$.
Faithfully flat descent along the displayed torsor gives mutually
inverse equivalences
\begin{equation}\label{eq:morita-functors}
 A\text{-Mod}\longrightarrow A'\text{-Mod},\quad M\mapsto M^T,
 \qquad
 N\longmapsto B\otimes_C N,
\end{equation}
where $h\in H$ acts on the latter by
$h(b\otimes n)=h(b)\otimes(hT)n$.
The descent isomorphisms $B\otimes_C M^T\simeq M$ and
$(B\otimes_C N)^T\simeq N$ are $H$-equivariant.
If $\sigma^{|F_0|}=t_0\in T$, the indicated $H$-action satisfies
$\sigma^{|F_0|}(b\otimes n)=t_0(b)\otimes n$.
It is exact, preserves finite projectives, and commutes with flat
base change.  Flat base change commutes with invariants, which
are a finite equalizer; the assertions can equally be checked on
the split torsor above.

The inverse image of the free left $A'$-module is the finite
projective left $A$-module
\[
              Q=B\otimes_C(C\mathbin{\#}F_0).
\]
Transport right multiplication by $(\sigma T)^{-1}$ to an
$A$-linear automorphism $\alpha$ of $Q$.  The pair $(Q,\alpha)$
defines an element $\beta\in K_1(A)$: add a projective complement
and extend $\alpha$ by the identity.  Extend $\beta$ by the identity on the $e_P$
summand to $K_1(R[D])$.

Over $\Q$ put $e=(1-e_P)e_T=e_T-e_I$.  Freeness on the nontrivial
$P$-characters makes $e$ a full idempotent of $A_\Q$.
The rational form of \eqref{eq:morita-functors} is its corner
equivalence, since
\[
 C_\Q\mathbin{\#}F_0\simeq eA_\Q e,
       \qquad c[hT]\longmapsto ch e.
\]
It is well-defined because $te=e$.  More explicitly,
\[
 Q_\Q\simeq A_\Q e,
       \qquad b\otimes c[hT]\longmapsto bch e
\]
is an $A_\Q$-linear isomorphism compatible with right corner
multiplication.  The summands $B_\Q h e$ for $hT\in H/T$ have
disjoint coset supports, which also verifies bijectivity of this map.
It identifies $\alpha$ with right multiplication by $\sigma^{-1}e$.
Since $\sigma$ commutes with $e$, extending by the identity under
$A_\Q=A_\Q e\oplus A_\Q(1-e)$ gives right multiplication by
\begin{equation}\label{eq:v-morita}
                  v=1-e+\sigma^{-1}e.
\end{equation}
Thus the rational image of $\beta$ is $[v]$.  This class comes from
$K_1(R[D])$, so its relative boundary at every $\ell\ne p$ is zero.

At $p$, $e_T\in\Z_p[D]$, and
\[
 u=1-e_T+\sigma^{-1}e_T\in\Z_p[D]^\times,
       \qquad u^{-1}=1-e_T+\sigma e_T.
\]
The orthogonal decomposition $e_T=e_I+(e_T-e_I)$ gives the exact
group-algebra identity $u=\lambda_I v$.  Hence
$\partial_p[\lambda_I]=-\partial_p[v]$.
The latter is the entire global boundary of $-[v]$, since its
other local components vanish.  Its class is zero.

For the arithmetic application the ramification facts in Section~1
verify all the hypotheses.  On every simple component on which
$\lambda_I$ is nontrivial the character factors through the cyclic
group $D/I$ and has degree one.  Thus
$\Nrd(\lambda_I)=\lambda_I$, so the ordinary boundary just
computed is exactly \eqref{eq:c-definition}.
\end{proof}

\section{Finite-field identities and integral coordinates}
\label{sec:finitefield}

Fix an odd prime $p$, let $k=\F_q$, $q=p^f$, and write $P=k^+$
additively.  Its group basis is denoted $[a]$, with identity
$[0]$.  Powers $a^0$ in polynomial formulas, including at zero,
mean $1$.

\begin{lemma}\label{lem:divided-powers}
In $k[P][z]$ put
\[
 E_q(z)=\sum_{a\in k}\bigl(1-(a-z)^{q-1}\bigr)[a]
          =\sum_{n=0}^{q-1}c_nz^n.
\]
Then $c_0=[0]$, and
\[
 c_n=-\sum_{a\in k}a^{q-1-n}[a]\quad(1\le n\le q-1).
\]
One has
\begin{equation}\label{eq:dp}
 c_ic_j=\begin{cases}\binom{i+j}{i}c_{i+j},&i+j<q,\\
                          0,&i+j\ge q.
           \end{cases}
\end{equation}
If $n=\sum_i n_ip^i$, $0\le n_i<p$, then
\begin{equation}\label{eq:dp-digits}
        \prod_i c_{p^i}^{n_i}=\left(\prod_i n_i!\right)c_n.
\end{equation}
Moreover, with $\Phi$ acting on coefficients by Frobenius,
\begin{align}
 \Theta_q&:=\sum_{j=0}^{p-1}c_j
       =\sum_{a\in k}\bigl(1-a^{q-p}(a-1)^{p-1}\bigr)[a],
       \label{eq:theta-def}\\
 \prod_{i=0}^{f-1}\Phi^i(\Theta_q)&=[1].
       \label{eq:theta-norm}
\end{align}
\end{lemma}
\begin{proof}
For $b\in k$, $E_q(b)=[b]$.  Both sides of
$E_q(z)E_q(w)=E_q(z+w)$ have degree less than $q$ in each
variable and agree at every $(z,w)\in k^2$.  The evaluation map
on polynomials of degree less than $q$ in each variable is
injective, including for a finite-dimensional $k$-algebra of
coefficients.  This proves the polynomial identity.  Coefficient
comparison gives \eqref{eq:dp}; Lucas' binomial congruence, or
successive coefficient comparisons with no base-$p$ carries,
gives \eqref{eq:dp-digits}.

The coefficient formula uses
$\binom{q-1}{n}=(-1)^n$ in $k$.  Summing the first $p$
coefficients gives \eqref{eq:theta-def}, since
$(a-1)^{p-1}=1+a+\cdots+a^{p-1}$ in characteristic $p$.
Equation \eqref{eq:dp-digits} gives
\[
 E_q(z)=\prod_{i=0}^{f-1}\left(
      \sum_{j=0}^{p-1}\frac{c_{p^i}^{j}}{j!}z^{jp^i}
                               \right).
\]
The coefficient Frobenius satisfies
\[
 \Phi(c_{p^i})=c_{p^{i+1}}\quad(0\le i<f-1),
 \qquad \Phi(c_{p^{f-1}})=c_1.
\]
Thus the product in \eqref{eq:theta-norm} is $E_q(1)=[1]$.
\end{proof}

Let $E/\Q_p$ have residue field $k$, and let $\omega(a)$ be
the Teichm\"uller lift of $a$, with $\omega(0)=0$.  In
$\Ocal_E[P]$ set
\begin{equation}\label{eq:t-basis}
 t_n=-\sum_{a\ne0}\omega(a)^{-n}[a]\quad(1\le n<q-1),
 \qquad t_{q-1}=q[0]-\sum_{a\in k}[a].
\end{equation}
These are an $\Ocal_E$-basis of the augmentation ideal.  Indeed,
in the basis $[a]-[0]$, $a\ne0$, they give the multiplicative
Fourier matrix on the $q-1$ distinct Teichm\"uller roots, up to
unit scalars.  Its determinant is a unit.  Under
$S_u([a])=[ua]$, $u\in k^\times$, the vector $t_n$ has weight
$\omega(u)^n$.
Each augmentation weight space, including the trivial one, has
rank one.  Reduction modulo $\mfr_E$ gives $t_n\mapsto c_n$.
The coefficients lie in the maximal unramified subring of $\Ocal_E$;
reduction modulo $p$ there followed by the natural map to $k$ gives the
same vectors.  This also specifies the reduction when $E$ is ramified.

\begin{lemma}\label{lem:integral-digit}
For $1\le n\le q-1$, $n=\sum_i n_ip^i$, there is a unit
$a_n\in\Ocal_E^\times$ such that
\begin{equation}\label{eq:integral-digit}
       \prod_i t_{p^i}^{n_i}=a_nt_n,
       \qquad \bar a_n=\prod_i n_i!.
\end{equation}
\end{lemma}
\begin{proof}
The product has augmentation zero and weight $n$, so it is an
integral scalar multiple of $t_n$.  Its reduction is the nonzero
multiple given by \eqref{eq:dp-digits}.  This includes $n=q-1$,
whose digits are all $p-1$.
\end{proof}

\section{A maximal weak extension and an integral resolvent bound}
\label{sec:hopf}

\subsection{The polynomial and its normal-basis generator}

We first prove the valuation criterion of
\cite[Theorem 5.2(iii)]{Johnston} in the form needed below.

\begin{lemma}\label{lem:valuation-criterion}
Let $F/E$ be a totally and weakly ramified Galois $p$-extension,
with group $P$ of order $n$.  If $h\equiv1\pmod n$, then every
$\gamma\in F$ with $v_F(\gamma)=h$ is an $\Ocal_E[P]$-basis
of $\mfr_F^h$.
\end{lemma}
\begin{proof}
Write $h=1+rn$, $r\in\Z$.  The different exponent is $2n-2$,
so the trace-ideal formula gives
\[
 \Tr_{F/E}(\mfr_F^h)=\mfr_E^{r+1},\qquad
 \Tr_{F/E}(\mfr_F^{h+1})=\mfr_E^{r+2}.
\]
Trace therefore induces a nonzero map between the one-dimensional
$k_E$-spaces $\mfr_F^h/\mfr_F^{h+1}$ and
$\mfr_E^{r+1}/\mfr_E^{r+2}$.  It is an isomorphism.  Consequently
\[
 v_F(\Tr_{F/E}\gamma)=n(r+1)=h+n-1<h+n,
\]
so the trace of $\gamma$ survives in the $n$-dimensional
$k_E[P]$-module $V=\mfr_F^h/\pi_E\mfr_F^h$.

The augmentation ideal $J$ of $k_E[P]$ is nilpotent.  Indeed,
for $P\ne1$ choose a central element $c$ of order $p$ and argue
by induction on $|P|$.  If the augmentation ideal of
$k_E[P/\langle c\rangle]$ has $N$-th power zero, then
$J^N\subseteq(c-1)k_E[P]$ and $J^{Np}=0$, since
$(c-1)^p=0$.  The case $P=1$ starts the induction.
Every nonzero left ideal $L$ of $k_E[P]$ contains $\sum_{g\in P}g$:
for the largest $j$ with $J^jL\ne0$, the space $J^jL$ is killed
by $J$ and hence consists of $P$-invariants.  In the regular module,
invariance under all left translations forces all coefficients to
be equal, so this invariant space is $k_E\sum_{g\in P}g$.

The map $k_E[P]\to V$ sending $a$ to $a\bar\gamma$ is injective.
A nonzero kernel would contain $\sum_g g$, whose value is the
nonzero image of $\Tr_{F/E}\gamma$.  Both spaces have dimension
$n$, so the map is an isomorphism.  Its integral lift
$\Ocal_E[P]\to\mfr_F^h$ is surjective by Nakayama's lemma and
injective because both $\Ocal_E$-modules have rank $n$.
\end{proof}

\begin{proposition}\label{prop:polynomial}
Let $E/\Q_p$ be finite, $p$ odd, with uniformizer $\pi$ and
residue field $k=\F_q$.  If
\begin{equation}\label{eq:beta-polynomial}
             \beta^q-\pi\beta^{q-1}+\pi=0,
\end{equation}
then $M=E(\beta)$ is the totally and weakly ramified abelian
extension with norm group
$\pi^\Z\mu_{q-1}U_E^2$.  It has group $P\simeq k^+$, and
\begin{equation}\label{eq:alpha}
      \alpha=\beta/\pi,\qquad
      \Acal_{M/E}=\Ocal_E[P]\alpha,\qquad
      \Tr_{M/E}(\alpha)=1.
\end{equation}
\end{proposition}
\begin{proof}
The polynomial is Eisenstein, so $[M:E]=q$ and $\beta$ is a
uniformizer.  Put $F(X)=X^q-\pi X^{q-1}+\pi$.  The polynomial
\[
                 \beta^{-2q}F(\beta+\beta^2Y)
\]
is integral and reduces to $Y^q-Y$.  For $1\le j<q$, the term
from $X^q$ has valuation
$v_M\binom qj+q+j-2q\ge j$, since
$v_M(p)\ge q$.  From the second monomial the linear coefficient
is $-\pi(q-1)\beta^{-q}\equiv-1\pmod\beta$, using
$\pi/\beta^q=(\beta^{q-1}-1)^{-1}$.  Its higher coefficients
have valuations at least $j-1$.  The leading $Y^q$ coefficient
is one.  Hensel's lemma gives $q$ roots
\[
       \beta_a=\beta+\beta^2Y_a,\qquad \bar Y_a=a\in k.
\]
They all lie in $M$, and $v_M(\beta_a-\beta)=2$ for $a\ne0$.
Thus $M/E$ is Galois with $P_0=P_1=P$ and $P_2=1$.
The coefficient of $\beta^2$ in $\sigma(\beta)-\beta$ adds under
composition: substituting
$\sigma(\beta)=\beta+a\beta^2+O(\beta^3)$ and
$\tau(\beta)=\beta+b\beta^2+O(\beta^3)$ gives coefficient $a+b$.
Its kernel is $P_2=1$.  Since $|P|=q$, it identifies $P$ with $k^+$.

Its conductor is two, so its norm group contains $U_E^2$.
On $\mu_{q-1}\subset E$ the norm is the $q$-th power map,
which is the identity.  Also $\Nm_{M/E}(\beta)=-\pi$, and
$\Nm_{M/E}(-1)=-1$ because $q$ is odd; hence $\pi$ is a norm.
Since $U_E^1/U_E^2\simeq k^+$, the displayed subgroup has
index $q$, giving equality by local class field theory.

The different exponent is $2(q-1)$, so
$\Acal_{M/E}=\mfr_M^{1-q}$.  The element $\beta/\pi$ has that
valuation, and its trace is one by the coefficient of $X^{q-1}$.
Lemma~\ref{lem:valuation-criterion}, with $h=1-q$, makes it a
free generator.
\end{proof}

For the Lubin--Tate formal $\Ocal_E$-module $\mathcal F$ with
$[\pi]_{\mathcal F}(X)=\pi X+X^q$, choose division points
$z_1=[\pi]_{\mathcal F}(z_2)$ with $z_1^{q-1}=-\pi$.
Put $K_1=E(z_1)$ and $N=E(z_2)$.  Then
$X^{q-1}+\pi$ is Eisenstein over $E$, and
$X^q+\pi X-z_1$ is Eisenstein over $K_1$.  Thus
$[K_1:E]=q-1$, $[N:K_1]=q$, and $k_N=k_E$.  With the
valuation extending $v_E$,
\[
 v_E(z_1)=\frac1{q-1},\qquad
 v_E(z_2)=\frac1{q(q-1)}.
\]
The element
$\beta=z_1/z_2$ satisfies \eqref{eq:beta-polynomial}:
$\beta=\pi+z_2^{q-1}$ and
$\beta^{q-1}=-\pi/(\beta-\pi)$.
The tame subgroup of $\Gal(N/E)$ scales $z_1,z_2$ by the
same Teichm\"uller root, so $E(\beta)$ is its fixed field.
Thus the polynomial realizes the second-level maximal weak
Lubin--Tate extension for every finite $E/\Q_p$.

\subsection{The integral Hopf order}

Put $C_0=\Ocal_{K_1}[[T]]/(\pi T+T^q)$, with comultiplication
induced by $\mathcal F$.  This is a finite free algebra of rank $q$.
For $f(T)=\pi T+T^q$, one has
\[
 f'(T)=\pi\bigl(1+(q/\pi)T^{q-1}\bigr).
\]
Here $q/\pi$ is integral and $T$ is topologically nilpotent in $C_0$,
so the second factor is a unit.  The trace-dual lattice of $C_0$
is $f'(T)^{-1}C_0=\pi^{-1}C_0$.  To verify the trace-dual formula,
Lagrange interpolation at the roots of $f$ gives
\[
 \sum_{f(g)=0}\frac{g^j}{f'(g)}=
 \begin{cases}0,&0\le j<q-1,\\1,&j=q-1.\end{cases}
\]
Higher powers reduce integrally using the monic polynomial $f$.
The trace-pairing matrix between $(T^i/f'(T))_{0\le i<q}$ and
$(T^j)_{0\le j<q}$ therefore has entry zero for $i+j<q-1$,
entry one for $i+j=q-1$, and integral remaining entries.
Its determinant is a unit, proving the formula.

Over $K_1$ the evaluation algebra is a product indexed by
$\mathcal F[\pi]$.  The functional represented by a function $d$
under the trace pairing corresponds to $\sum_g d(g)[g]$.
The dual of the formal-group comultiplication is multiplication in
the group algebra.  Hence the Cartier dual is the commutative Hopf
order
\begin{equation}\label{eq:hopf-order}
 \mathcal H=\left\{\pi^{-1}\sum_{g\in\mathcal F[\pi]}
                        b(g)[g]:
            b\in\Ocal_{K_1}[[T]]/(\pi T+T^q)\right\}
             \subseteq \pi^{-1}\Ocal_{K_1}[P].
\end{equation}
This is the order in \cite[Proposition 6.5, $m=r=1$]{BleyBoltje}.
The element $[0]$ is the image of $\pi+T^{q-1}$ in
\eqref{eq:hopf-order}.  Replacing the highest monomial by this
element and subtracting the augmentation of each remaining vector
gives the basis $[0]$ together with
$\pi^{-1}\sum_g g^i([g]-[0])$, $0\le i\le q-2$.
For $1\le i\le q-2$ this vector is $z_1^{-(q-1-i)}t_{q-1-i}$;
for $i=0$ it is $-\pi^{-1}t_{q-1}$.
Using $z_1^{q-1}=-\pi$, the basis reads
\begin{equation}\label{eq:hopf-basis}
 \mathcal H=\Ocal_{K_1}[0]\oplus
        \bigoplus_{n=1}^{q-1}\Ocal_{K_1}d_n,
        \qquad d_n=z_1^{-n}t_n.
\end{equation}
In particular its augmentation ideal $J_{\mathcal H}$ is the
sum of the $d_n$ lines.  For an integral coefficient extension $S$ of
$\Ocal_{K_1}$, write $\mathcal H_S=S\otimes_{\Ocal_{K_1}}\mathcal H$
and $J_{\mathcal H_S}=S\otimes_{\Ocal_{K_1}}J_{\mathcal H}$.
For a finite extension $N/K_1$, we abbreviate $\mathcal H_{\Ocal_N}$
by $\mathcal H_N$, with the same convention for its augmentation ideal.
For $n=q-1$ the equality follows from
$d_{q-1}=-\pi^{-1}(q[0]-\sum_a[a])$; the term $q[0]$ gives the augmentation-zero vector in the trivial weight.

\begin{lemma}\label{lem:hopf-frobenius}
For every finite integral coefficient extension
$\Ocal_{K_1}\subseteq S$ and $v\in J_{\mathcal H}\otimes S$,
\begin{equation}\label{eq:hopf-frob}
                 v^p\in(p/\pi)(J_{\mathcal H}\otimes S).
\end{equation}
\end{lemma}
\begin{proof}
Equation \eqref{eq:integral-digit} implies that
$J_{\mathcal H}$ is generated as an ideal by
$d_1,d_p,\ldots,d_{p^{f-1}}$.  Weight considerations give
\[
 t_{p^i}^p=b_it_{p^{i+1}}\ (i<f-1),\qquad
 t_{p^{f-1}}^p=b_{f-1}t_1.
\]
Each $b_i\in p\Ocal_E$.  Indeed the $p$-th power of an
augmentation-zero element of $\Ocal_E[P]/p$ is zero, because
$P$ has exponent $p$, and each target vector has a unit
coefficient.  Write $b_i=pu_i$.  Dividing by the powers of
$z_1$, and using $z_1^{q-1}=-\pi$ at the last index, gives
\[
 d_{p^i}^p=pu_id_{p^{i+1}}\ (i<f-1),\qquad
 d_{p^{f-1}}^p=-(p/\pi)u_{f-1}d_1.
\]
The quotient by $(p/\pi)\mathcal H_S$ has characteristic $p$
(and is zero if $p/\pi$ is a unit).  Its commutative Frobenius
kills all these augmentation generators, and hence every
element of the augmentation ideal.  The direct sum
$\mathcal H_S=S[0]\oplus J_{\mathcal H_S}$ identifies
$J_{\mathcal H_S}\cap(p/\pi)\mathcal H_S$ with
$(p/\pi)J_{\mathcal H_S}$, proving the assertion.
\end{proof}

\begin{proposition}[Uniform resolvent power bound]\label{prop:hopf-bound}
For the generator in \eqref{eq:alpha}, either indexing convention
for its group resolvent $R$ satisfies
\begin{equation}\label{eq:hopf-bound}
            R^p-1\in(p/\pi)I_{\Ocal_E[P]}.
\end{equation}
In particular $R^p$ is an augmentation-one unit of $\Ocal_E[P]$.
\end{proposition}
\begin{proof}
Put $f(X)=\pi X+X^q$ and use the labels
$g_a=\omega(a)z_1$ on $\mathcal F[\pi]$.  Consider the
group-valued series
\[
 U(X)=\pi^{-1}\sum_{a\in k}
            \frac{f(X)}{g_a+_{\mathcal F}X}[a].
\]
This notation denotes a formal power series.  To verify its
integral meaning, write
\[
 h(T,X)=\frac{f(T+_{\mathcal F}X)}{T+_{\mathcal F}X}
       =\pi+(T+_{\mathcal F}X)^{q-1}
       =\sum_{j\ge0}h_j(T)X^j.
\]
All $h_j(T)$ have integral coefficients.  At a torsion point
$g_a$, the numerator equals $f(X)$.  Formula
\eqref{eq:hopf-order} therefore places every coefficient of
$U(X)$ in $\mathcal H$.  Also $U(0)=[0]$.

There is an exact augmentation identity.  The $q$ series
$g_a+_{\mathcal F}X$ are the roots of
$Y^q+\pi Y-f(X)$.  Their $(q-1)$-st Newton sum is
$-(q-1)\pi$.  Thus $\eps(U(X))=1$, and
\[
                     U(X)-1\in XJ_{\mathcal H}[[X]].
\]
Evaluation at $z_2$ converges in the finite free
$\Ocal_N$-module $\mathcal H_N$.  Let
$\tau_a\in\Gal(N/K_1)$ be defined by
$\tau_a(z_2)=g_a+_{\mathcal F}z_2$.
Since $N=MK_1$, restriction identifies this group with $P$, and
\[
 \tau_a(\alpha)=\frac{z_1}{\pi(g_a+_{\mathcal F}z_2)},
 \qquad U(z_2)=\sum_{a\in k}\tau_a(\alpha)[a].
\]
Thus $U(z_2)$ is the resolvent with these additive labels.
The involution $[a]\mapsto[-a]$ gives inverse indices and
preserves the lattices in the calculation.  Hence
$R=1+z_2v$ with $v\in J_{\mathcal H_N}$.
Lemma~\ref{lem:hopf-frobenius} and the binomial expansion give
\begin{equation}\label{eq:strict-hopf}
 R^p-1\in pz_2J_{\mathcal H_N}
              +(p/\pi)z_2^pJ_{\mathcal H_N}
          \subseteq(p/\pi)\mfr_N\mathcal H_N.
\end{equation}

All coefficients of $R$ lie in $M$.  Coefficient action of
$\tau_b\in P$ gives $\tau_b(R)=[-b]R$ with plus
indices; hence $R^p\in E[P]$.  By \eqref{eq:hopf-order}, every
coefficient of $\mfr_N\mathcal H_N$ has $E$-normalized
valuation strictly greater than $-1$.  A coefficient lying
also in $E$ therefore has nonnegative integral valuation.
Consequently
\[
       (\mfr_N\mathcal H_N)\cap E[P]\subseteq\Ocal_E[P].
\]
Divide \eqref{eq:strict-hopf} by $p/\pi$ and intersect with
$E[P]$.  Its augmentation is zero, proving
\eqref{eq:hopf-bound}.  An augmentation-one element of a local
coefficient ring's $p$-group ring is a unit; alternatively its
reduction lies in $1+I_{k[P]}$, a nilpotent augmentation ideal.
\end{proof}

\section{An unramified residue formula}\label{sec:theta}

Assume in this section that $E/\Q_p$ is unramified, with residue
field $k=\F_q$, $q=p^f$, and take $\pi=p$ in the preceding
construction.  We determine the reduction of the $p$-th power of the
resolvent in $k[P]$.

\begin{theorem}\label{thm:theta}
Label $P$ by
$\overline{(\sigma_a(\beta)-\beta)/\beta^2}=a\in k$, and put
\[
                 R_+=\sum_{a\in k}\sigma_a(\beta/p)[a].
\]
Then
\begin{equation}\label{eq:theta-arithmetic}
       R_+^p\in\Ocal_E[P],\qquad
       R_+^p\bmod p=\Theta_q.
\end{equation}
\end{theorem}

\subsection{Gauss sums and carries}

Put $\lambda=\zeta_p-1$ and set
\[
 \psi(a)=\zeta_p^{\Tr_{k/\F_p}(a)},\qquad
 \mathcal G=\sum_{a\ne0}\omega(a)^{-1}\psi(a),\qquad
 J=\mathcal G^{p-1}.
\]
\begin{lemma}\label{lem:gauss-carry}
One has $J\in p\Ocal_E^\times$, $J/p\equiv-1\pmod p$, and
\begin{equation}\label{eq:p-carry}
 t_{p^i}^p=Jt_{p^{i+1}}\quad(i<f-1),\qquad
 t_{p^{f-1}}^p=Jt_1.
\end{equation}
For $1\le n\le q-1$, let $s(n)$ be its base-$p$ digit sum,
and let $\operatorname{rot}(n)$ be the cyclic digit rotation,
equivalently $pn$ modulo $q-1$ represented in
$\{1,\ldots,q-1\}$.  Then
\begin{equation}\label{eq:general-carry}
 t_n^p=p^{s(n)}\kappa_nt_{\operatorname{rot}(n)},\qquad
 \kappa_n\in\Ocal_E^\times,\quad
 \bar\kappa_n=(-1)^{s(n)}.
\end{equation}
\end{lemma}
\begin{proof}
The constant coefficient of the $\lambda$-expansion of
$\mathcal G$ is zero.  The coefficient of $\lambda$ reduces to
\[
 \sum_{a\ne0}a^{-1}\Tr_{k/\F_p}(a)
   =\sum_{i=0}^{f-1}\sum_{a\ne0}a^{p^i-1}=-1.
\]
Only $i=0$ contributes.  Hence $\mathcal G\equiv-\lambda$
modulo $\lambda^2$.  For $b\in\F_p^\times$, the automorphism
$\zeta_p\mapsto\zeta_p^b$ multiplies $\mathcal G$ by $\omega(b)$.
Since $E$ is unramified, it is linearly disjoint from
$\Q_p(\zeta_p)$, so $J\in E$.  The cyclotomic equation gives
$\lambda^{p-1}/p\equiv-1\pmod\lambda$.  Thus
$J\in p\Ocal_E^\times$ and $J/p\equiv-1\pmod\lambda$.
Since $(\lambda)\cap\Ocal_E=p\Ocal_E$, the latter congruence
is $J/p\equiv-1\pmod p$.

For all $i$, changing variables by Frobenius and using invariance
of the finite-field trace gives
$\sum_{a\ne0}\omega(a)^{-p^i}\psi(a)=\mathcal G$.
At the additive character $\psi_b(a)=\psi(ba)$, $b\ne0$,
\[
             \psi_b(t_{p^i})=-\omega(b)^{p^i}\mathcal G.
\]
All these vectors vanish at the trivial character.  Character
evaluation separates the characteristic-zero group algebra and
therefore proves \eqref{eq:p-carry}, including the wrap
$\omega(b)^q=\omega(b)$.

Apply \eqref{eq:p-carry} to \eqref{eq:integral-digit}.  This gives
\[
 t_n^p=J^{s(n)}\frac{a_{\operatorname{rot}(n)}}{a_n^p}
                         t_{\operatorname{rot}(n)}.
\]
Rotation preserves the product of digit factorials, which lies
in $\F_p^\times$.  The asserted leading unit follows.  The case
$n=q-1$ is included; it also follows directly from
$t_{q-1}^p=q^{p-1}t_{q-1}$.
\end{proof}

\subsection{A weighted integral algebra}

Use $N=E(z_2)$ as in Section~\ref{sec:hopf}, and normalize
$v(p)=1$.  Then $v(\beta)=1/q$.  Put
\[
 v_0=[0],\qquad v_n=\beta^{-n}t_n\ (1\le n\le q-1),
 \qquad B=\bigoplus_{n=0}^{q-1}\Ocal_Nv_n.
\]
\begin{lemma}\label{lem:weighted-algebra}
The lattice $B$ is a commutative ring,
$pB\subseteq\mfr_N\Ocal_N[P]$, and every element of $B$ has
integral $p$-th power.  The rule
\begin{equation}\label{eq:weighted-frob}
 B/\mfr_N B\longrightarrow k[P],\qquad
           b\longmapsto b^p\bmod\mfr_N\Ocal_N[P]
\end{equation}
is a well-defined Frobenius-semilinear ring map.  Moreover, for
$1\le n\le q-1$,
\begin{equation}\label{eq:top-digit}
 v_n^p\bmod\mfr_N\Ocal_N[P]=
 \begin{cases}c_j,&n=j q/p,\ 1\le j<p,\\
                0,&\text{otherwise}
 \end{cases}
 \quad\text{in }k[P].
\end{equation}
\end{lemma}
\begin{proof}
For $m+n\le q-1$, weight and augmentation show that
$t_mt_n$ is an integral multiple of $t_{m+n}$.  For
$m+n>q-1$, write $l=m+n-(q-1)$.  The same argument gives
$t_mt_n=b t_l$, and \eqref{eq:dp} shows $b\in p\Ocal_E$.
Then $b\beta^{-(q-1)}$ is integral, since its valuation is at
least $1/q$.  These two cases prove that $B$ is a ring.
Also $v(p\beta^{-n})=1-n/q>0$ for all its basis vectors,
so $pB\subseteq\mfr_N\Ocal_N[P]$.

Equation \eqref{eq:general-carry} gives
\[
 v_n^p=p^{s(n)}\beta^{-pn}\kappa_n
                         t_{\operatorname{rot}(n)}.
\]
Its coefficients are integral because
\[
 s(n)-\frac{pn}{q}
       =\sum_{i=0}^{f-1}n_i\bigl(1-p^{i+1-f}\bigr)\ge0.
\]
Equality is possible exactly when every
nonzero digit of $n$ is the top digit, namely $n=j q/p$.
For a general element of $B$, the pure terms in its $p$-th
power are integral by this estimate.  Every mixed multinomial
coefficient is divisible by $p$, so every mixed term lies in
$pB\subseteq\mfr_N\Ocal_N[P]$.  If the element belongs to
$\mfr_N B$, its pure terms have strictly positive valuation as
well.  These facts prove the well-defined additive and
semilinear assertions in \eqref{eq:weighted-frob};
multiplicativity follows from commutativity.

For $n=j q/p$, its digit sum is $j$ and its rotation is $j$.
Thus
$v_n^p=(p/\beta^q)^j\kappa_n t_j$.
Equation \eqref{eq:beta-polynomial} gives
$p/\beta^q\equiv-1\pmod{\mfr_N}$, while
$\kappa_n\equiv(-1)^j$.  This proves \eqref{eq:top-digit}.
\end{proof}

\subsection{The formal-group calculation}

Write
\[
 \mathcal F(X,Y)^{q-1}=\sum_{m,j\ge0}h_{m,j}X^mY^j.
\]
The Teichm\"uller endomorphisms are $X\mapsto\omega(u)X$:
they commute with $pX+X^q$, and uniqueness of the associated
Lubin--Tate endomorphism gives this assertion.  Hence
$\mathcal F(\omega(u)X,\omega(u)Y)=
\omega(u)\mathcal F(X,Y)$ and
\begin{equation}\label{eq:homogeneity}
 h_{m,j}=0\quad\text{unless }m+j\equiv0\pmod{q-1}.
\end{equation}
The degree-$q-1$ homogeneous part is $(X+Y)^{q-1}$.

For the plus labels consider
\[
 U_+(X)=p^{-1}\sum_{a\in k}
            \bigl(p+\mathcal F(X,-\omega(a)z_1)^{q-1}\bigr)[a].
\]
The same Newton-sum argument as before gives
$U_+(0)=[0]$ and $\eps(U_+(X))=1$ exactly.
Its value at $z_2$ is $R_+$, since
$[p]_{\mathcal F}(\mathcal F(z_2,-\omega(a)z_1))=z_1$
and hence
$p+\mathcal F(z_2,-\omega(a)z_1)^{q-1}
=z_1/\mathcal F(z_2,-\omega(a)z_1)$.
We verify that this translation gives the stated labels.
Every nonlinear monomial $X^iY^j$ of $\mathcal F(X,Y)$ has $i,j\ge1$.
Teichm\"uller equivariance gives $i+j\equiv1\pmod{q-1}$, and hence
$i+j\ge q$.  Since $v(z_1)=qv(z_2)$ and
$v(\beta)=(q-1)v(z_2)$, its value at
$(X,Y)=(z_2,-\omega(a)z_1)$, divided by $z_2$, has valuation at least
\[
 (q-2)v(z_2)+v(z_1)=2v(\beta).
\]
Consequently
\[
 \frac{\mathcal F(z_2,-\omega(a)z_1)}{z_2}
       =1-\omega(a)\beta+O(\beta^2),
 \qquad
 \frac{z_1}{\mathcal F(z_2,-\omega(a)z_1)}
       =\beta+\omega(a)\beta^2+O(\beta^3).
\]
Reduction of $\omega(a)$ gives the positive first ramification coefficient
$a$ in Theorem~\ref{thm:theta}.

For $1\le n<q-1$, projecting onto the weight-$n$ augmentation
line shows that the coefficient of $t_n$ is
\begin{equation}\label{eq:weight-series}
 z_1^{-n}X^n
 \sum_{k,l\ge0}(-1)^n h_{n+k(q-1),\,q-1-n+l(q-1)}
                         (-p)^l X^{k(q-1)}.
\end{equation}
Indeed \eqref{eq:homogeneity} restricts the contributing powers
to $j=q-1-n+l(q-1)$ and $m=n+k(q-1)$.
The sum over $a\ne0$ of $\omega(a)^j[a]$ is $-t_n$, so its
contribution is
\[
 -p^{-1}(-1)^j z_1^j h_{m,j}X^m
 =z_1^{-n}X^n(-1)^n h_{m,j}(-p)^lX^{k(q-1)}.
\]
Here $(-1)^j=(-1)^n$ and $z_1^{q-1}=-p$.
Every coefficient in the inner series is integral.  After removing
the common leading factor and setting $X=z_2$, each remaining scalar
has valuation $v(p^l z_2^{k(q-1)})=l+k/q$.  This proves convergence
of the double series, and every summand other than $k=l=0$ has positive
valuation; the leading residue is
$(-1)^n\binom{q-1}{n}=1$.

For the trivial weight, compute the coefficient at the identity.
The coefficient at $[0]$ of $U_+(X)$ is exactly
$1+X^{q-1}/p$.  The vectors $t_n$ for $n<q-1$ have zero
$[0]$-coefficient, and $t_{q-1}$ has coefficient $q-1$.
Using augmentation one, the entire positive-degree trivial
weight is therefore
\[
                    \frac{X^{q-1}}{p(q-1)}\,t_{q-1}.
\]
At $z_2$ this is
$-\beta^{-(q-1)}t_{q-1}/(q-1)$, with leading coefficient one.
Combining all weights proves
\begin{equation}\label{eq:weighted-comparison}
 R_+=1+\sum_{n=1}^{q-1}A_nv_n,
 \qquad A_n\in\Ocal_N,\quad A_n\equiv1\pmod{\mfr_N}.
\end{equation}
In particular $R_+\in B$ and
$R_+-(1+\sum_{n=1}^{q-1}v_n)\in\mfr_N B$.

\begin{proof}[Proof of Theorem~\ref{thm:theta}]
Apply \eqref{eq:weighted-frob} to
\eqref{eq:weighted-comparison}.  Equation \eqref{eq:top-digit}
gives
\[
 R_+^p\in\Ocal_N[P],\qquad
 \overline{R_+^p}=[0]+\sum_{j=1}^{p-1}c_j=\Theta_q
                    \quad\text{in }k[P].
\]
The resolvent covariance
$\sigma_b(R_+)=[-b]R_+$ implies $R_+^p\in E[P]$.
Intersecting gives integrality in $\Ocal_E[P]$.
Since $E$ is unramified,
$\mfr_N\cap\Ocal_E=p\Ocal_E$, so this is exactly
\eqref{eq:theta-arithmetic}.
\end{proof}

\begin{remark}\label{rem:precision}
The calculation uses successively the lattices $B$ and $\Ocal_N[P]$:
the resolvents are compared modulo $\mfr_NB$, and their $p$-th powers
modulo $\mfr_N\Ocal_N[P]$.  Descent to $E$ then changes the latter
modulus to $p\Ocal_E[P]$.
\end{remark}

\section{Semilinear descent and the absolute logarithm}
\label{sec:semilinear}

Let $E/\Q_p$ be arbitrary, let $K/E$ be an unramified extension
of odd degree $m$, choose $\pi\in E$ a uniformizer, and put
$q=|k_K|$.  If $E$ is absolutely unramified, choose $\pi=p$.
Construct $M=K(\beta)$ with
$\beta^q-\pi\beta^{q-1}+\pi=0$.
This polynomial is Eisenstein over both $E$ and $K$.
Thus $E(\beta)/E$ is totally ramified and disjoint from $K/E$.
Every element of $\Gal(K/E)$ extends uniquely to $M$ fixing
$\beta$, and these extensions form a subgroup.  Consequently
\begin{equation}\label{eq:canonical-group}
 \Gamma=\Gal(M/E)=P\rtimes C,
 \qquad P=k_K^+,\quad C=\langle\sigma\rangle\simeq C_m,
\end{equation}
where $\sigma$ acts on $P$ by residue Frobenius and fixes
$\alpha=\beta/\pi$.  The extension is weakly ramified and
has inertia exactly $P$.

Let $\delta$ be a trace-one integral normal-basis generator of
$K/E$.  Such a generator is obtained by lifting a normal basis
of $k_K/k_E$: its trace is nonzero, since a zero trace would be
a nontrivial linear relation among the conjugates.  The lift has
unit trace, and division by that trace gives $\delta$.
The element $b=\alpha\delta$ is an
$\Ocal_E[\Gamma]$-basis of $\Acal_{M/E}$: its conjugates are
$g(\alpha)\sigma^j(\delta)$, the product of the two successive
bases.  With inverse indices one has the exact factorization
\begin{equation}\label{eq:resolvent-factorization}
 r_\Gamma(b)=U_Cr_P,\quad
 U_C=\sum_{j=0}^{m-1}\sigma^j(\delta)\sigma^{-j}\in\Ocal_K[C]^\times,
 \quad r_P=\sum_{g\in P}g(\alpha)g^{-1}.
\end{equation}
The order of the factors matters: the term on the right indexed
by $(g,j)$ is
$g(\alpha)\sigma^j(\delta)\sigma^{-j}g^{-1}$, as required.

The unit assertion for $U_C$ follows from the trace pairing.
Let $\delta^*$ generate the normal basis dual to $\delta$.
The extension $K/E$ is unramified, so $\delta^*\in\Ocal_K$.
Then
\begin{equation}\label{eq:unramified-resolvent-inverse}
 U_C^{-1}=\sum_{j=0}^{m-1}\sigma^j(\delta^*)\sigma^j.
\end{equation}
Indeed the coefficient of $\sigma^k$ in the product is
$\Tr_{K/E}(\delta\,\sigma^k(\delta^*))$, which is $1$ for
$k=0$ and $0$ otherwise.

By the Hopf bound, $r_P^p\in\Ocal_K[P]$ has augmentation one.
In a finite splitting field, every value of a linear character of the
$p$-group $P$ on a group element has residue one.  Hence every
character value of $r_P^p$ has residue one.  A $p$-th root of
such a value is a unit with residue one, so every character value
of $r_P$ is principal.  Its logarithm $\ell=\log r_P$ is therefore
defined in the split group algebra.  Coefficient action by $g\in P$
changes $r_P$ to $r_Pg$; the logarithm kills the commuting
finite-order element $g$, giving $\ell\in K[P]$.
Since $\sigma(\alpha)=\alpha$, coefficient action by $\sigma$
changes $r_P$ to $\sigma^{-1}r_P\sigma$ on its abstract
group labels.  Thus
\begin{equation}\label{eq:descended-log}
 z=\phi_\Gamma(\ell)\in E[\Conj(\Gamma)],\qquad
 y_0=\Tr_{E/\Q_p}(z).
\end{equation}
If $\ell=\sum_{g\in P}a_gg$, the coefficient of a
$\Gamma$-conjugacy class $\mathcal C$ in $z$ is
$\sum_{g\in\mathcal C\cap P}a_g$.
Coefficient action by $\sigma$ permutes these summands, so this
sum belongs to $E$.  A lower valuation bound for the $a_g$ is
preserved by these sums.

\begin{theorem}\label{thm:semilinear-log}
For every canonical model \eqref{eq:canonical-group},
\begin{equation}\label{eq:semilinear-log-integral}
             y_0\in\phi_\Gamma(I_{\Z_p[P]}).
\end{equation}
\end{theorem}
\begin{proof}
The support is contained in the classes lying in $P$, and the
augmentation is zero.  It remains to prove integral
coefficients.  Suppose first $e=e_E\ge2$.  By the Hopf bound,
$r_P^p=1+w$ with $w\in\mfr_K^{e-1}I_{\Ocal_K[P]}$.
The coefficient action of $\sigma$ on $w^n$ is again label
conjugation, so $\phi_\Gamma(w^n)$ has coefficients in
$\mfr_E^{n(e-1)}$.  The coefficients of the $n$-th term of
$\phi_\Gamma(p^{-1}\log(1+w))$ therefore lie in
$\mfr_E^{n(e-1)-e(1+v_p(n))}$.  The trace-ideal formula places
their absolute traces in
\[
 p^{\left\lfloor\left(n(e-1)-e(1+v_p(n))+d_E\right)/e\right\rfloor}\Z_p.
\]
They are integral if
\[
                   n(e-1)+d_E\ge e(1+v_p(n)).
\]
As $d_E\ge e-1$,
the difference is at least
\[
 n(e-1)-1-e v_p(n)\ge n-1-2v_p(n)\ge0.
\]
Indeed, for $a=v_p(n)$,
\[
 n(e-1)-1-ea=(n-1-2a)+(e-2)(n-a)\ge0,
\]
because $n\ge p^a\ge1+2a$ and $n\ge a$.
The valuations tend to infinity, so the
series and its termwise trace converge in the integral
conjugacy-class lattice.

Suppose now $E/\Q_p$ is unramified of degree $f_0$, and put
$[K:\Q_p]=f=f_0m$.  We also write $\Phi$ for the arithmetic Frobenius
of $K/\Q_p$, acting coefficientwise on $\Ocal_K[P]$ and lifting the
finite-field Frobenius.  Put
$r_+=\sum_{g\in P}g(\alpha)g$.
The involution $g\mapsto g^{-1}$ sends $r_+$ to $r_P$ and
commutes with coefficient trace and passage to conjugacy classes.
It suffices to prove integrality of
$\Tr_{E/\Q_p}\phi_\Gamma(\log r_+)$.
Theorem~\ref{thm:theta} gives
$r_+^p\bmod p=\Theta_q=\sum_{j<p}c_1^j/j!$.

The Artin--Hasse series
\[
 \AH(X)=\exp\left(\sum_{n\ge0}\frac{X^{p^n}}{p^n}\right)
       =\prod_{\substack{d\ge1\\p\nmid d}}
                         (1-X^d)^{-\mu(d)/d}
\]
has $p$-integral coefficients; here $\mu$ is the M\"obius function.
Taking formal logarithms of
the product proves the identity: the sum of the M\"obius
function over the prime-to-$p$ divisors of an integer is zero
unless that integer is a power of $p$.  Each product exponent
is in $\Z_p$, making its binomial expansion integral.
The element $t_1$ is topologically nilpotent in
$\Ocal_K[P]$, since its reduction belongs to the nilpotent
augmentation ideal.  Therefore $\AH(t_1)$ converges in the
original order, has augmentation one, and is a unit.  Since
$t_1^p\in p\Ocal_K[P]$,
\[
          \AH(t_1)\bmod p=\sum_{j<p}c_1^j/j!=\Theta_q.
\]
Hence $r_+^p\AH(t_1)^{-1}\in1+p\Ocal_K[P]$ and
\begin{equation}\label{eq:ah-comparison}
       \log(r_+^p)\equiv\log\AH(t_1)
                                      \pmod{p\Ocal_K[P]}.
\end{equation}
To evaluate the formal logarithmic identity for $\AH$ at $t_1$,
observe that $t_1^n\in p^{\lfloor n/p\rfloor}\Ocal_K[P]$.
In the expansion of the logarithm of an integral series in
$1+X\Z_p[[X]]$, a term of total degree $n$ has denominator
$j\le n$.  Its evaluated valuation is therefore at least
$\lfloor n/p\rfloor-\lfloor\log_p n\rfloor$, which is nonnegative
and tends to infinity.  For nonnegativity, if
$a=\lfloor\log_p n\rfloor\ge1$, then
$\lfloor n/p\rfloor\ge p^{a-1}\ge a$.
There are only finitely many terms of each total degree,
so the logarithmic expansion and its rearrangement converge in the
integral group ring.  Thus
\[
 \log\AH(t_1)=\sum_{n\ge0}\frac{t_1^{p^n}}{p^n}
                      \in\Ocal_K[P].
\]
Together with \eqref{eq:ah-comparison}, this proves
$p\log r_+\in\Ocal_K[P]$.

Iterating \eqref{eq:p-carry} gives
\[
        t_1^{p^n}=J^{(p^n-1)/(p-1)}
                             t_{p^n\bmod(q-1)}.
\]
For $n\ge2$, after division by $p^n$ the scalar has valuation
$(p^n-1)/(p-1)-n\ge p-1$.  The convergent Artin--Hasse
logarithm and $J/p\equiv-1$ thus give
\begin{equation}\label{eq:ah-coboundary}
       p\log r_+\equiv t_1-\Phi(t_1)
                                           \pmod{p\Ocal_K[P]}.
\end{equation}
For $f=1$, the coefficient Frobenius fixes $t_1$.

The class coefficients of $\log r_+$ belong to $E$ by the
same orbit-sum calculation used in \eqref{eq:descended-log}.
The embeddings of $E/\Q_p$ extend to $\Phi^i$ on $K$,
$0\le i<f_0$.  Applying the class quotient and summing
\eqref{eq:ah-coboundary} gives, in the integral class lattice,
\begin{align*}
 p\Tr_{E/\Q_p}\phi_\Gamma(\log r_+)
 &=\sum_{i=0}^{f_0-1}\Phi^i\bigl(\phi_\Gamma(p\log r_+)\bigr)\\
 &\equiv\phi_\Gamma\bigl(t_1-\Phi^{f_0}(t_1)\bigr)\pmod p.
\end{align*}
Since $\sigma$ acts on $P$ by $a\mapsto a^{p^{f_0}}$,
$\Phi^{f_0}(t_1)=\sigma^{-1}t_1\sigma$.  The last class
vector is therefore zero.  The left side belongs to
$\Z_p[\Conj(\Gamma)]$, and
$p\Ocal_K\cap\Q_p=p\Z_p$.  Dividing by $p$ proves the
required integrality for plus indices.  The group involution
then gives $y_0\in\Z_p[\Conj(\Gamma)]$.

Finally, integral augmentation-zero sums of classes supported
in $P$ are precisely the image of the integral augmentation
ideal of $\Z_p[P]$: choose one representative from each
class in $P$.  This proves \eqref{eq:semilinear-log-integral}.
\end{proof}

\section{Determinants for pure wild inertia}
\label{sec:rationality}

\subsection{Gauss-sum identities}

We recall the Gauss-sum identities in the normalization of
Section~\ref{sec:framework}.  For a representation $V$ let $a_E(V)$ be its
Artin conductor exponent.  If $\eta$ is an unramified linear character, then
\begin{equation}\label{eq:gauss-twist}
 \tau_E(\chi\eta)=
   \eta(\sigma)^{-a_E(\chi)-d_E\chi(1)}\tau_E(\chi).
\end{equation}
Gauss sums are inductive in degree zero.  The standard additive character
$\psi_{\Q_p}$ is trivial on $\Z_p$ and sends $p^{-n}$ to
$\zeta_{p^n}$; put
$\psi_E=\psi_{\Q_p}\circ\Tr_{E/\Q_p}$.
Choose $c_{E,2}\Ocal_E=\pi_E^2\Dcal_{E/\Q_p}$.
For a representation $V$ with character $\chi$, define
\begin{equation}\label{eq:weak-modification}
 \tau_E^\star(\chi)=\tau_E(\chi)y_2(\chi)^{-1}
                              \Det_\chi(\rec_E(c_{E,2})),
 \qquad
 y_2(\chi)=(-1)^{\dim V^P}\det(\sigma^2\mid V^P).
\end{equation}
For a weak linear character $\theta$ of conductor two, there exists
$c_\theta$ generating
$\pi_E^2\Dcal_{E/\Q_p}$ such that
$\theta(1+y)^{-1}=\psi_E(c_\theta^{-1}y)$ for
$y\in\pi_E\Ocal_E$, and
\begin{equation}\label{eq:pv-formula}
 \tau_E^\star(\theta-\theta^2)
       =\theta\left(\rec_E\left(\frac{c_\theta}{4c_{E,2}}\right)\right)
                           \psi_E(c_\theta^{-1})^{-1}.
\end{equation}
For weak linear characters of conductor zero or two, this modification
is unchanged under unramified twists.  It equals $-1$ on an
unramified linear character.
These formulas are \cite[Definition 3.6 and Propositions 3.8--3.9]{PV}.
When $\theta$ is a linear character of a possibly nonabelian inducing
subgroup $H$, we apply them to the abelian quotient $H/\ker\theta$.
Equivalently, for an extension $M/B$ with group $H$, the formulas concern
the abelian extension $M^{\ker\theta}/B$.  Reciprocity, the conductor,
and the Gauss sum of $\theta$ all factor through this quotient.
Inductivity in degree zero and the Gauss-sum conventions are
reviewed in \cite[Section 3.2]{PV} and
\cite[Section 4A and Remark 4.6]{BBH}.  Formula
\eqref{eq:gauss-twist} is the ordinary unramified Gauss-twist
formula in those conventions; its exponent includes the
absolute different of the additive character.

\begin{lemma}[Covariance in the monomial models]\label{lem:gauss-covariance}
Suppose every irreducible character of an odd-order local
Galois group $D$ is induced from a linear character of a
subgroup.  Put
$q(\chi)=\tau_E(\chi)/\tau_E(\psi_2\chi)$.
Then
\begin{equation}\label{eq:gauss-covariance}
 \omega(q(\chi))=q(\chi^\omega)
              \Det_{\chi^\omega}(\rec_E(\kappa(\omega))).
\end{equation}
Multiplying $\tau_E$ by a rational determinant function does
not change this covariance for the resulting twisted ratio.
\end{lemma}
\begin{proof}
For a ramified linear character $\theta$ of a local field $B$,
write the standard finite Gauss sum as
\[
       \tau_B(\theta)=\sum_u
                 \theta(\rec_B(u/c))\psi_B(u/c),
\]
where $c$ generates its conductor times the absolute different
and the sum uses the usual representatives of the unit
quotient.  Applying $\omega$ and replacing $u$ by
$\kappa(\omega)u$ gives
\[
 \omega(\tau_B(\theta))=
       \theta^\omega(\rec_B(\kappa(\omega)))^{-1}
                          \tau_B(\theta^\omega).
\]
The same formula holds for unramified $\theta$, since its
value on this unit is one.  Dividing the formulas for
$\theta$ and $\theta^2$ gives the positive factor
$\theta^\omega(\rec_B(\kappa(\omega)))$.

If $\chi=\Ind_H^D\theta$ and $B=F^H$, then
\begin{equation}\label{eq:adams-induction}
          \psi_2\Ind_H^D\theta=\Ind_H^D(\theta^2).
\end{equation}
Indeed an element lies in a conjugate of $H$ if and only if
its square does: an inverse of $2$ modulo the exponent of
$D$ recovers the element from its square.  The induction
character formulas then agree term by term.  Inductivity of
Gauss sums for $\theta-\theta^2$, a degree-zero virtual
character, gives
$\tau_E(\chi-\psi_2\chi)=\tau_B(\theta-\theta^2)$.

The determinant of an induced linear character is its
transfer character times the sign of the permutation action
on $D/H$.  The latter is trivial for odd $D$.  Local
reciprocity identifies this transfer with inclusion
$E^\times\hookrightarrow B^\times$.  Thus
\[
 \theta^\omega(\rec_B(\kappa(\omega)))
       =\Det_{\chi^\omega}(\rec_E(\kappa(\omega))),
\]
which proves \eqref{eq:gauss-covariance}.  Rational
modification factors and their Adams transforms are
$\Omega_{\Q_p}$-equivariant, proving the final assertion.
\end{proof}

\begin{lemma}[The twist exponent in the models used here]
\label{lem:model-twist}
Formula \eqref{eq:gauss-twist} follows from the linear
Gauss-sum formula and degree-zero induction for both
the pure wild models \eqref{eq:canonical-group} and
the tame models \eqref{eq:tame-split-group}.
\end{lemma}
\begin{proof}
For a ramified linear character $\theta$ of $B$,
the finite sum in Lemma~\ref{lem:gauss-covariance}
has $v_B(c)=a_B(\theta)+d_B$.  An unramified
linear character $\nu_B$ is trivial on every summation
unit $u$, so twisting multiplies the sum by
$\nu_B(\pi_B)^{-a_B(\theta)-d_B}$.  For an
unramified $\theta$, the formula
$\tau_B(\theta)=\theta(\rec_B(\pi_B))^{-d_B}$
gives the same assertion with conductor zero.

Write $\Gamma$ for the group of either model, and let $\nu$ be an
unramified linear character of $\Gamma$.
If $\chi=\Ind_H^\Gamma\theta$ and $B=M^H$, put
$\nu_B=\Res_H^\Gamma\nu$.
Degree-zero induction applied to
$\theta\nu_B-\theta$ cancels the induction
constant.  Here $\nu_B(\pi_B)$ abbreviates evaluation
on $\rec_B(\pi_B)$, and similarly over $E$.  Since
$\nu_B(\pi_B)=\nu(\pi_E)^{[k_B:k_E]}$, its exponent
is $[k_B:k_E](a_B(\theta)+d_B)$.
For a nontrivial wild irreducible in the pure
wild model, $B/E$ is unramified of degree
$r=\chi(1)$, $a_B(\theta)=2$, $d_B=d_E$,
and $a_E(\chi)=2r$.  The exponent is thus
$r(2+d_E)=a_E(\chi)+d_E\chi(1)$.

For a wild irreducible in the tame model, put
$Q=T\times C_n$, $A=\ker(Q\to\Aut(P))$,
$H=P\times A$, and $b=|Q/A|=\chi(1)$.
The field $B/E$ has ramification index
$t=|T|$ and residue degree $b/t$.
It is tame, so
$d_B=t d_E+t-1$, while $a_B(\theta)=2$.
The lower ramification formula gives
$a_E(\chi)=b+b/t$.  Consequently
\[
 \frac bt(2+d_B)=b+\frac bt+d_E b
                         =a_E(\chi)+d_E\chi(1).
\]
All other irreducibles in the two models are
linear and were covered by the first paragraph.
This proves \eqref{eq:gauss-twist} in the two families of models.
\end{proof}

\subsection{A weak modification}

Return to $\Gamma=P\rtimes C_m$ in
\eqref{eq:canonical-group}, and put
\[
 q^\star(\chi)=
                \frac{\tau_E^\star(\chi)}{\tau_E^\star(\psi_2\chi)}.
\]

\begin{lemma}\label{lem:qstar}
The function $q^\star$ is invariant under unramified linear character
twists and takes $p$-power root-of-unity values.  On every
$P$-trivial irreducible it equals one.  It has the covariance
\eqref{eq:gauss-covariance}.
\end{lemma}
\begin{proof}
Weakness and $I=P$ give
$a_E(V)=2(\dim V-\dim V^P)$.
For an unramified twist, the exponent contributed by
\eqref{eq:gauss-twist}, by $y_2^{-1}$, and by the determinant
of $c_{E,2}$ is respectively
\[
 -a_E(V)-d_E\dim V,\qquad -2\dim V^P,\qquad
                                      (d_E+2)\dim V.
\]
Their sum is zero.  Thus $\tau_E^\star$, and hence
$q^\star$, is twist invariant.

Every irreducible is induced from a linear character of
$H=P\rtimes C_\lambda$, where $C_\lambda$ is the stabilizer
in $C$ of a linear character $\lambda$ of $P$.  An invariant
$\lambda$ extends to $H$ by giving its cyclic complement
value one; all extensions are unramified twists.  This is
the elementary Clifford description for an abelian normal
subgroup with cyclic complement.  If $\lambda\ne1$, put
$B=M^H$; it is unramified over $E$.  Choose
$c_{B,2}=c_{E,2}$, which generates the requisite ideal since
the absolute different extends along an unramified
extension.  Degree-zero induction, \eqref{eq:adams-induction},
and the determinant transfer formula identify
\[
                q_E^\star(\chi)=
                  \tau_B^\star(\theta-\theta^2).
\]
There are no inertia invariants in these nontrivial wild
characters.  By the unramified-twist part of
\cite[Proposition 3.8]{PV}, remove the unramified part of
$\theta$.  The remaining character has order $p$ and
conductor two.  Formula \eqref{eq:pv-formula} then expresses
the ratio as a product of a $p$-power root from the character
and a $p$-power root from the additive character.
If $\lambda=1$, $\chi$ is unramified and linear; twist
invariance gives $q^\star(\chi)=q^\star(1)=1$.
The displayed Clifford description also verifies the
monomial hypothesis of Lemma~\ref{lem:gauss-covariance}.
The modification factors in \eqref{eq:weak-modification} are
rational, proving its covariance claim.
\end{proof}

\subsection{Unramified determinant factors}

Choose representatives $\tau$ for the absolute embeddings of
$E$ in $\Q_p^c$, with coefficient lifts, and define
\begin{equation}\label{eq:F0}
       F_0(\chi)=\prod_\tau\Det_\chi(\tau(r_P)).
\end{equation}
Put $\bar P=P/(\sigma-1)P$, so
$\Gamma^{\ab}=\bar P\times C$.  Let
$h_P:\Omega_E\longrightarrow\bar P$ be the projection of
the restriction homomorphism to $\Gamma^{\ab}$, and write
$h_{P,E}:E^\times\to\bar P$ for its reciprocity version.

For coefficient action by $g\in P$, $r_P$ changes to $r_Pg$;
for coefficient action by $\sigma$ it changes by label
conjugation.  Determinants discard the latter.  Hence the
determinant cocycle of $r_P$ is precisely $h_P$.
If $\omega\tau=\tau'\gamma_{\omega,\tau}$ with
$\gamma_{\omega,\tau}\in\Omega_E$, the cocycle factors in
\eqref{eq:F0} multiply to
$\prod_\tau h_P(\gamma_{\omega,\tau})$.
This is the corestriction of $h_P$.  Permuting the coset
representatives therefore gives
\begin{equation}\label{eq:norm-covariance}
 \omega(F_0(\chi))=F_0(\chi^\omega)
       \Det_{\chi^\omega}\bigl((\operatorname{cor}h_P)(\omega)\bigr).
\end{equation}
Here $\operatorname{cor}$ is corestriction of the finite abelian-valued
Galois character.  It is the transfer corresponding under reciprocity to the inclusion $\Q_p^\times\hookrightarrow
E^\times$.  On inertia of $\Q_p$ it therefore satisfies
\begin{equation}\label{eq:inertia-corestriction}
        (\operatorname{cor}h_P)(\omega)
                   =h_{P,E}(\kappa(\omega)^{-1}).
\end{equation}

Since a unit has image in inertia, Lemma~\ref{lem:qstar}
implies that the cocycle of $F_0q^\star$ is
\begin{equation}\label{eq:residual-cocycle}
 \eta(\omega)=(\operatorname{cor}h_P)(\omega)
                           h_{P,E}(\kappa(\omega))\in\bar P.
\end{equation}
It is an unramified homomorphism by
\eqref{eq:inertia-corestriction}.  Pick $d\in P$ above its
value at arithmetic Frobenius.  Sending Frobenius to $d$
defines an unramified homomorphism $h_U:\Omega_{\Q_p}\to P$.
Let $S/\Q_p$ be unramified of degree $|\langle d\rangle|$,
write $\operatorname{Fr}_S$ for its arithmetic Frobenius, and
choose a trace-one integral normal-basis generator $\delta_0$.
The resolvent
\[
 U=\sum_{j=0}^{|\langle d\rangle|-1}
              \operatorname{Fr}_S^j(\delta_0)d^{-j}
\]
satisfies
\begin{equation}\label{eq:auxiliary-U}
 U\in\Ocal_S[P]^\times,\qquad \eps(U)=1,
 \qquad \omega(U)=U h_U(\omega)
\end{equation}
by the trace-dual inverse calculation
\eqref{eq:unramified-resolvent-inverse} and the identity
$\operatorname{Fr}_S(U)=Ud$.
Its determinant in $\Gamma$ has cocycle
\eqref{eq:residual-cocycle}.

There is a different unramified determinant in
\eqref{eq:resolvent-factorization}.  The absolute norm of
$\Det(U_C)$ is the determinant of
\[
                     V=\prod_\tau\tau(U_C).
\]
This product is formed inside the commutative $C$-group
algebra.  Both $V$ and its inverse are integral.  Its
coefficient cocycle is the corestriction of the unramified
$C$-valued character for $K/E$.  Under reciprocity this is
the restriction of an unramified valuation character to
$\Q_p^\times$, hence is unramified.  Thus inertia fixes
$V$ coefficientwise, and
\begin{equation}\label{eq:V-unramified}
                 V\in\Ocal_{\Q_p^{\ur}}[C]^\times.
\end{equation}
\begin{proposition}[A rational representative]\label{prop:purewild-representative}
For every canonical pure wild model with arbitrary odd $m$,
the function
\begin{equation}\label{eq:fstar}
                f^\star=F_0q^\star/\Det(U)
\end{equation}
is rational in the sense of \eqref{eq:rational-tuple}, has
principal coordinates, satisfies $f^\star(\one)=1$, and has the properties
\begin{align}
 a_{M/E}-c_{M/E}&=\delta_{p,\Gamma}(f^\star),
                         \label{eq:actual-purewild}\\
 f^\star(\chi\nu)&=f^\star(\chi)
       &&\text{for every unramified linear character }\nu,
                         \label{eq:fstar-twist}\\
 \logdet(f^\star)&\in\phi_\Gamma(I_{\Z_p[P]}).
                         \label{eq:fstar-log}
\end{align}
Here $\logdet f$ is the unique rational class vector satisfying
$\chi(\logdet f)=\log(f(\chi))$ for every $\chi\in\Irr(\Gamma)$.
\end{proposition}
\begin{proof}
Equations \eqref{eq:norm-covariance}--\eqref{eq:auxiliary-U}
cancel the cocycle and prove rationality of $f^\star$.
Every linear-character value of
$r_P$ is principal by the Hopf bound.  Restriction to $P$
makes each determinant in $F_0$ a product of these values.
Lemma~\ref{lem:qstar} supplies principal values for
$q^\star$.  The augmentation-one unit $U\in\Ocal_S[P]^\times$
has principal values on $P$, hence principal determinant
values in $\Gamma$.  The trivial coordinate of all three
factors is one.  Both resolvent factors are supported in
$P$, and $q^\star$ is twist invariant; this proves
\eqref{eq:fstar-twist}.

To identify the arithmetic class, the two modifications
$y_1,y_2$ give the exact determinant identity
\begin{equation}\label{eq:q-prime-star}
       \frac{q'}{q^\star}=
          \Det(\rec_E(c_{E,2}))\Det(\lambda_P),
       \qquad\lambda_P=1-e_P+\sigma^{-1}e_P.
\end{equation}
On $P$-trivial characters the quotient of the $y$-factors is
$\chi(\sigma)^{-1}$; on all others it is one.  The ratio of
the determinant modification and its Adams transform is
$\Det_\chi(\rec_E(c_{E,2}))^{-1}$, giving the stated sign
when it is moved to $q'/q^\star$.
Apply \eqref{eq:actual-comparison} and factor the normal
basis as in \eqref{eq:resolvent-factorization}.  The scalar
there, $V$ in \eqref{eq:V-unramified}, $U$ in
\eqref{eq:auxiliary-U}, and any lift to $\Gamma$ of the reciprocity
image in
\eqref{eq:q-prime-star} are integral group-ring unit
determinants after tame coefficient extension.  The remaining
factor is precisely $f^\star\lambda_P$.  Consequently
\[
       j^t(a_{M/E}-c_{M/E})=j^t\delta_{p,\Gamma}(f^\star).
\]
The left side is rational by Proposition~\ref{ext:bbh}; the right side is
rational by the explicit cocycle calculation above.  Taylor injectivity
\eqref{eq:taylor} proves \eqref{eq:actual-purewild}.

It remains to check the integrality of the ordinary logarithm of $U$.
Put $I=I_{\Ocal_S[P]}$.  For $x\in I$ one has $x^p\in pI$, since $P$
has exponent $p$.  Hence $x^n/n$ is integral, using
$\lfloor n/p\rfloor\ge v_p(n)$, and these terms tend to
zero.  Thus $\log(1+I)\subseteq I$ for this elementary
abelian group.  The covariance of $U$ is multiplication by
finite-order commuting group elements, so its logarithm is
Galois invariant.  Therefore
\[
                         \log U\in I_{\Z_p[P]}.
\]
Lemma~\ref{lem:qstar} gives
$\log q^\star=0$, and Theorem~\ref{thm:semilinear-log}
computes $\logdet F_0=y_0$.  It follows that
$\logdet f^\star=y_0-\phi_\Gamma(\log U)$ is in the
claimed lattice.
\end{proof}

Proposition~\ref{prop:c-zero} also gives
\begin{equation}\label{eq:purewild-czero}
                              \cl(c_{M/E})=0.
\end{equation}

\section{Local \texorpdfstring{$p$}{p}-groups and pure wild inertia}
\label{sec:pgroup}

\subsection{First moments and the integral logarithm}

\begin{proposition}\label{prop:canonical-pgroup}
If $m$ in the canonical model \eqref{eq:canonical-group} is
a power of $p$, then $x(M/E)=0$.
\end{proposition}
\begin{proof}
Put $\Lambda=\Z_p[\Gamma]$, $I=\ker\eps$, and
$y=\logdet f^\star$.  Proposition
\ref{prop:purewild-representative} gives
$y\in\phi_\Gamma(I_{\Z_p[P]})$; its augmentation is zero
and $\Psi(y)=0$, since every element of $P$ has $p$-th
power one.

Conjugacy differences belong to $I^2$.  Thus
\begin{equation}\label{eq:first-moment-quotient}
 \phi_\Gamma(I)/\phi_\Gamma(I^2)
         \simeq I/I^2\simeq\Z_p\otimes_\Z\Gamma^{\ab}.
\end{equation}
The last isomorphism sends $g-1$ to $g$ additively; the
relation $gh-1\equiv(g-1)+(h-1)\pmod{I^2}$ gives the
standard augmentation presentation.  Since
$\Gamma^{\ab}=\bar P\times C$, the moment of $y$ lies
in the exponent-$p$ summand $\bar P$.

For every character $\lambda$ of $\bar P$, extend it
trivially on $C$ to $\Gamma$.  It has order dividing $p$.
Rationality of $f^\star$ places its coordinate in
$\Q_p(\zeta_p)$, and that coordinate is principal.  For
odd $p$, the logarithm of a principal unit of
$\Q_p(\zeta_p)$ lies in $(\zeta_p-1)^2\Ocal_{\Q_p(\zeta_p)}$.
Indeed $U^1/U^2$ is generated by the image of $\zeta_p$,
so $U^1=\mu_pU^2$, and logarithm on $U^2$ takes values in
the second ideal.  Write an integral augmentation-zero lift
of $y$ supported on $P$ as $\sum_g y_g g$, and write
$\lambda(g)=\zeta_p^{a_g}$.  Modulo $(\zeta_p-1)^2$,
\[
       \lambda(y)=(\zeta_p-1)\sum_g y_ga_g.
\]
The coefficient sum belongs to $\Z_p$, and
$(\zeta_p-1)\Ocal_{\Q_p(\zeta_p)}\cap\Z_p=p\Z_p$.
Every such first moment is therefore zero modulo $p$.
The characters separate $\bar P$, so its moment in
\eqref{eq:first-moment-quotient} is zero.  Hence
\begin{equation}\label{eq:y-I2}
                         y\in\phi_\Gamma(I^2).
\end{equation}

Theorem~\ref{ext:cpt} now supplies
$v\in1+I^2$ with $\mathcal L(v)=p y$, because
$(p-\Psi)y=p y$.  On the augmentation-zero rational
conjugacy-class space, $\Psi$ is nilpotent: if the exponent
of $\Gamma$ divides $p^s$, then $\Psi^s$ sends every class
to $[1]$ and hence kills every augmentation-zero vector.
Thus $p-\Psi$ is invertible there.  It follows that
\[
        \phi_\Gamma(\log v)=y,
       \qquad z:=f^\star/\Det(v)\quad\text{satisfies }\log z=0.
\]
The coordinates of $\Det(v)$ are principal: on a stable
lattice over a splitting valuation ring, every composition
factor modulo $p$ of a $p$-group representation is trivial,
and an augmentation-one unit has determinant one on this
reduction.  Hence $z$ is a rational tuple of principal
units with zero logarithm.  Each coordinate is a $p$-power
root of unity.

We next view $z$ as a global central element.  Every character
field of $\Gamma$ is contained in $\Q(\zeta_{p^s})$.
Its completion lies in $\Q_p(\zeta_{p^s})$, whose
$p$-power roots of unity have order at most $p^s$.
Thus every root coordinate of $z$ is already a root in
this common cyclotomic field.  The prime $p$ is unique in
$\Q(\zeta_{p^s})$, and the global and local cyclotomic
Galois groups identify.  Their actions on characters
therefore have the same orbits and stabilizers.
The local equivariance of $z$ is exactly global
equivariance, so
\[
                         z\in\zeta(\Q[\Gamma])^\times.
\]
Choose its global $K_1$ preimage by reduced norm.  For
$\ell\ne p$, the order $\Z_\ell[\Gamma]$ is maximal,
and root-of-unity reduced-norm coordinates are units.
Its local boundary is zero there.  Its $p$-boundary is
therefore a global boundary and has zero class.  The
factor $\Det(v)$ already has zero $p$-boundary.
Equations \eqref{eq:actual-purewild} and \eqref{eq:purewild-czero}
give $x(M/E)=0$.
\end{proof}

\subsection{A universal unramified cover}

\begin{lemma}\label{lem:universal-cover}
Let $F/E$ be an odd-degree weak local extension with
nontrivial inertia equal to its wild inertia $P$.  It is a Galois
subextension of a canonical model
$M/E$ of the form \eqref{eq:canonical-group}.
If its group is a $p$-group, the canonical group can also
be taken to be a $p$-group.
\end{lemma}
\begin{proof}
Put $K=F^P$; then $K/E$ is unramified and cyclic.
The extension $F/K$ is totally weak elementary abelian,
with reciprocity character $h:K^\times\to P$ killing
$U_K^2$ and the prime-to-$p$ roots of unity.
Choose a uniformizer $\pi_E$ of $E$, taking $p$ if $E$
is unramified.  Enlarge $K$ by an unramified extension
$K'/K$ of degree $p$.  The extension $FK'/K'$ is still
totally and weakly ramified and has reciprocity map
$h'=h\circ\Nm_{K'/K}$.  In particular,
\[
                    h'(\pi_E)=h(\pi_E)^p=1.
\]
It kills $U_{K'}^2$ and prime-to-$p$ roots as well.
Its norm subgroup therefore contains
$\pi_E^\Z\mu_{|k_{K'}|-1}U_{K'}^2$.
Proposition~\ref{prop:polynomial} and local class field
theory show that $FK'$ lies in the maximal weak field
$M=K'(\beta)$ for this subgroup.  Since $\pi_E\in E$
and $K'/E$ is unramified, this is the canonical
semilinear model.  The original $F/E$ is Galois, so its
group is a quotient of the canonical group.  If $[K:E]$
is a power of $p$, then so is $[K':E]$, proving the last
claim.  Only unramified base changes have been made.
\end{proof}

\begin{corollary}\label{cor:all-pgroups}
For every weak local extension with odd $p$-group
Galois group, $x(F/E)=0$.
\end{corollary}
\begin{proof}
If its wild inertia is trivial, the extension is tame and
the assertion follows from Proposition~\ref{ext:bbh}(iv).
Otherwise its tame inertia quotient is trivial.  Apply
Lemma~\ref{lem:universal-cover}, Proposition
\ref{prop:canonical-pgroup}, and normal deflation from
Lemma~\ref{lem:local-functoriality}.
\end{proof}

\begin{theorem}\label{thm:purewild}
For every odd-degree weak local extension with $I=P$,
one has $x(F/E)=0$.
\end{theorem}
\begin{proof}
If $P=1$, the extension is tame, so $x(F/E)=0$.
Assume $P\ne1$; then $p$ is odd.  The universal cover
reduces to the canonical model with
$m=p^a n$, $(n,p)=1$.  Let
$H=P\rtimes C_{p^a}$; it is normal of index $n$ in
$\Gamma$.  Restriction of $x(M/E)$ to $H$ is zero by
Corollary~\ref{cor:all-pgroups}.  The tensor identity
for induction and restriction gives
\[
 \Ind_H^\Gamma\Res_H^\Gamma\chi
           =\sum_{\nu\in(\Gamma/H)^\vee}\chi\nu.
\]
All these characters $\nu$ are unramified.  By
\eqref{eq:fstar-twist} and \eqref{eq:indres},
\[
         \Ind_H^\Gamma\Res_H^\Gamma f^\star
                                      =(f^\star)^n.
\]
As $x(M/E)=\cl\delta(f^\star)$ by
\eqref{eq:actual-purewild} and \eqref{eq:purewild-czero},
it follows that $n x(M/E)=0$.
On the other hand $f^\star$ has principal coordinates,
so Lemma~\ref{lem:pro-p} makes its class $p$-primary.
Coprimality gives $x(M/E)=0$, and deflation proves the
general assertion.
\end{proof}

\begin{corollary}\label{cor:abelian}
For every odd-degree abelian weak local extension,
$x(F/E)=0$, for every finite base field $E/\Q_p$.
\end{corollary}
\begin{proof}
The tame case is Proposition~\ref{ext:bbh}(iv).
Otherwise a nontrivial tame inertia complement would
act both trivially, by abelianness, and faithfully
without fixed points on the nontrivial wild inertia.
Thus it is trivial, so $I=P$ and
Theorem~\ref{thm:purewild} applies.
\end{proof}

\section{Hyperelementary local groups and an inertia basis}
\label{sec:hyperelementary}

\begin{lemma}\label{lem:hyperelementary-structure}
Let $D$ be an odd-order hyperelementary group occurring in
a weak local extension of residue characteristic $p$ with
nontrivial wild inertia $P$.  Then one of the following
holds:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $I=P$;
\item $D$ is abelian;
\item
\begin{equation}\label{eq:tame-hyperelementary}
 D=P\rtimes Q,\qquad P=C_p,\qquad
 Q\text{ abelian of odd order prime to }p,
 \qquad I=P\rtimes T,
\end{equation}
where $T\le Q$ is nontrivial cyclic, acts faithfully on
$P$, and $Q/T$ is cyclic.
\end{enumerate}
\end{lemma}
\begin{proof}
First any normal $p'$-subgroup $N$ of $D$ is central,
cyclic, and unramified.  Indeed $[N,P]\subseteq N\cap P=1$.
An element of $N\cap I$ would induce a tame action
centralizing $P$; freeness of that action forces its
image in $I/P$ to be trivial, whence $N\cap I=1$.
Thus $N$ embeds in the cyclic group $D/I$.  Finally
$[D,N]\subseteq N\cap I=1$, proving centrality.

Write $D=C_n\rtimes Q_\ell$, with $(n,\ell)=1$ and
$Q_\ell$ an $\ell$-group; the splitting follows from
Schur--Zassenhaus.  If $\ell=p$, the preceding paragraph
makes $C_n$ central and unramified.  Thus
$D=C_n\times Q_p$ and its inertia is a $p$-group, giving
(i).

Suppose $\ell\ne p$.  The image of the normal $p$-group
$P$ in $D/C_n$ is trivial, so $P\subset C_n$.
As it is nontrivial elementary abelian, $P=C_p$.
Write $C_n=C_{p^a}\times C_s$, with $(s,p)=1$.
The factor $C_s$ is central and unramified.  If $a>1$,
every nontrivial $\ell$-power automorphism of
$C_{p^a}$ is nontrivial modulo $p$: the kernel of
$\Aut(C_{p^a})\to\Aut(C_p)$ is a $p$-group.
Such an automorphism has commutator subgroup all of
$C_{p^a}$.  But $[D,D]\subseteq I$, because $D/I$ is
cyclic, whereas the $p$-Sylow of $I$ is just $P=C_p$.
This contradiction shows that $Q_\ell$ acts trivially
on $C_{p^a}$.  Thus $P$ is central; the tame complement
in $I$ is trivial, and $Q_\ell$ embeds in $D/I$, so
$Q_\ell$ is cyclic.  In this case $D$ is abelian.

It remains that $a=1$.  All other prime Sylows
lie in the central unramified factor $C_s$;
thus $I$ has only $p$- and $\ell$-factors and
lies in $P\rtimes Q_\ell$.  Put $T=Q_\ell\cap I$.
It is a complement of $P$ in $I$, cyclic, and faithful
on $C_p$, so $|T|\mid p-1$.  Conjugation in $D$ on
tame inertia is a power of residue Frobenius.
The residue cardinality of $E$ is a power of $p$,
which is $1$ modulo $|T|$.  Consequently $T$ is
central in $Q_\ell$.  Also $Q_\ell/T$ is cyclic,
as it embeds in $D/I$; hence $Q_\ell$ is abelian.
Take $Q=C_s\times Q_\ell$.  If $T=1$ we are in
(i); otherwise all assertions in (iii) follow.
\end{proof}

Assume now the remaining case \eqref{eq:tame-hyperelementary}.
An unramified field extension gives the following split presentation.

\begin{lemma}\label{lem:tame-cover}
There is an unramified extension $M/F$, Galois over
$E$, such that
\begin{equation}\label{eq:tame-split-group}
 \Gamma=\Gal(M/E)=P\rtimes(T\times C_n)
                    =(P\rtimes T)\rtimes C_n,
\end{equation}
where $n$ is odd and prime to $p$, the inertia remains
$I=P\rtimes T$, and a generator $\sigma$ of $C_n$
centralizes $T$.  The projection $\Gamma\to D$ is
surjective.
\end{lemma}
\begin{proof}
Choose $\sigma_0\in Q$ projecting to the specified
arithmetic Frobenius in $Q/T$, and let $n$ be its order.  Let $E'/E$ be the
unramified extension of degree $n$, and put $M=FE'$.
Since $|Q/T|$ divides $n$, its maximal common unramified
subfield with $F$ is $F^I$.  Thus the Galois group is
the fiber product of $D$ and $C_n$ over $D/I$.
The element $(\sigma_0,\operatorname{Frob}_{E'/E})$
has order $n$ and splits the unramified quotient.
It centralizes the embedded $T$, since $Q$ is abelian.
The inertia is unchanged and its intersection with
this cyclic complement is trivial, proving
\eqref{eq:tame-split-group}.  Weak ramification is
preserved by this unramified base change.
\end{proof}

\begin{lemma}[A fixed inertia generator]\label{lem:fixed-generator}
Put $K=M^I=E'$ in \eqref{eq:tame-split-group}.
There exists $\alpha\in M^{C_n}$ such that
\[
      \Acal_{M/K}=\Ocal_K[I]\alpha.
\]
If $\delta$ is a trace-one integral normal-basis
generator of $K/E$, then $\alpha\delta$ is an
$\Ocal_E[\Gamma]$-basis of $\Acal_{M/E}$ and
\begin{equation}\label{eq:tame-resolvent-factor}
 r_\Gamma(\alpha\delta)=U_Cr_I(\alpha),
 \qquad U_C=\sum_{j=0}^{n-1}\sigma^j(\delta)\sigma^{-j}.
\end{equation}
\end{lemma}
\begin{proof}
Put $t=|T|$ and $h=1-p(t+1)/2$.
The different exponent is $p(t+1)-2$, so
$\Acal_{M/E}=\Acal_{M/K}=\mfr_M^h$ and
$h\equiv1\pmod p$.  Choose $a_0,b_0\in\Z$ with
$a_0p+b_0t=1$, and put
$T_0=T\times C_n$ and $S_0=P\rtimes C_n$.

The extension $M^{S_0}/E$ is cyclic, totally tamely ramified,
and of degree $t$.  Since $t\mid p-1$, the field $E$ contains
$\mu_t$.  Choose a generator $s$ of $T$ whose tame character
has value $\zeta_t$.  For a uniformizer
$u$ of $M^{S_0}$, set
\[
 \pi_s=\frac1t\sum_{j=0}^{t-1}\zeta_t^{-j}s^j(u).
\]
Then $\pi_s/u\equiv1$ modulo the maximal ideal, and
$s(\pi_s)=\zeta_t\pi_s$.  Thus $\pi_s$ is a uniformizer
and $\pi_s^t$ is a uniformizer of $E$.
Choose also a uniformizer $\pi_t$ of $M^{T_0}$.
Both $\pi_s$ and $\pi_t$ are fixed by $C_n$.

Put $B=M^P$.  The extensions $B/M^{S_0}$ and
$M^T/M^{T_0}$ are unramified.  Consequently $\pi_s$ and
$\pi_t$ are uniformizers of $B$ and $M^T$, respectively,
and $v_M(\pi_s)=p$, $v_M(\pi_t)=t$.
The element
\[
                  w=\pi_t^{hb_0}\pi_s^{ha_0}
\]
has valuation $h(tb_0+pa_0)=h$.
The extension $M/B$ is totally weakly ramified with group
$P=C_p$.  Lemma~\ref{lem:valuation-criterion} therefore gives
\[
                         \mfr_M^h=\Ocal_B[P]w.
\]

Choose $u_0,\ldots,u_{t-1}\in\Ocal_E^\times$ and put
\begin{equation}\label{eq:johnston-generator}
 \gamma=\pi_s^{ha_0}\sum_{i=0}^{t-1}u_i\pi_s^i,
 \qquad \alpha=\pi_t^{hb_0}\gamma.
\end{equation}
The polynomial $X^t-\pi_s^t$ is Eisenstein over $K$,
so $B=K(\pi_s)$ and
$\Ocal_B=\bigoplus_{i=0}^{t-1}\Ocal_K\pi_s^i$.
Relative to the basis $(\pi_s^{ha_0+i})_{0\le i<t}$ of
$\pi_s^{ha_0}\Ocal_B$, the conjugates $(s^j\gamma)_{0\le j<t}$
have matrix
\[
                 \bigl(u_i\zeta_t^{j(ha_0+i)}\bigr)_{i,j}.
\]
Removing the unit row factors $u_i$ and column factors
$\zeta_t^{jha_0}$ leaves the Fourier matrix
$(\zeta_t^{ij})_{i,j}$.  Its Vandermonde determinant
$\prod_{i<j}(\zeta_t^j-\zeta_t^i)$ is a unit, since $t$
is prime to $p$.  Hence
$\Ocal_K[T]\gamma=\pi_s^{ha_0}\Ocal_B$.
Substitution into the wild basis identity gives
\begin{align*}
 \mfr_M^h
 &=\bigoplus_{g\in P}g(\pi_t^{hb_0})\pi_s^{ha_0}\Ocal_B\\
 &=\bigoplus_{g\in P,\ \tau\in T}
         \Ocal_K\,g(\pi_t^{hb_0})\tau(\gamma)
   =\Ocal_K[I]\alpha.
\end{align*}
The last equality uses that $T$ fixes $\pi_t$ and $P$ fixes $B$.
This is Johnston's inertia generator
\cite[Proposition 7.1]{Johnston}; every factor in
\eqref{eq:johnston-generator} is fixed by $C_n$.

Finally, the elements $i(\alpha)\sigma^j(\delta)$,
$i\in I$ and $0\le j<n$, form an $\Ocal_E$-basis of
$\mfr_M^h$.  Since $\sigma$ fixes $\alpha$ and $I$ fixes $K$,
they are the $\Gamma$-conjugates of $\alpha\delta$.
With inverse indices,
\[
 r_\Gamma(\alpha\delta)
 =\sum_{i,j}i(\alpha)\sigma^j(\delta)\sigma^{-j}i^{-1}
 =\left(\sum_{j=0}^{n-1}\sigma^j(\delta)\sigma^{-j}\right)r_I(\alpha),
\]
proving \eqref{eq:tame-resolvent-factor}.
\end{proof}

\section{A conductor correction}
\label{sec:tame-correction}

Continue with \eqref{eq:tame-split-group} and its fixed
generator.  Since $\sigma$ commutes with $T$, put
\begin{equation}\label{eq:vT-lambda}
 v_T=1-e_T+\sigma e_T\in\Z_p[\Gamma]^\times,
 \qquad \lambda_I=1-e_I+\sigma^{-1}e_I.
\end{equation}
The inverse of $v_T$ is $1-e_T+\sigma^{-1}e_T$.
Choose $c_{E,1}$ generating
$\pi_E\Dcal_{E/\Q_p}$ and define
\begin{align}
 \tau_E^\sharp(\chi)
   &=\tau_E(\chi)\Det_\chi(\rec_E(c_{E,1}))
                     \Det_\chi(v_T)\Det_\chi(\lambda_I)^2,
                                \label{eq:sharp-definition}\\
 q^\sharp(\chi)&=
                \tau_E^\sharp(\chi)/\tau_E^\sharp(\psi_2\chi).
                                \label{eq:sharp-ratio}
\end{align}

\begin{lemma}[The conductor identity]\label{lem:conductor}
For every representation $V$ of $\Gamma$,
\begin{equation}\label{eq:conductor-identity}
             a_E(V)=\dim V+\dim V^T-2\dim V^I.
\end{equation}
Consequently $\tau_E^\sharp$ and $q^\sharp$ are
invariant under unramified linear character twists.
\end{lemma}
\begin{proof}
The lower ramification formula gives
\[
 a_E(V)=\dim V-\dim V^I+
                    \frac{\dim V-\dim V^P}{|T|}.
\]
On the sum of nontrivial $P$-weight spaces, $T$ acts
freely on the weights, so its invariant dimension is
$(\dim V-\dim V^P)/|T|$.  On $V^P$ its invariant
space is $V^I$.  Thus
$\dim V^T=\dim V^I+(\dim V-\dim V^P)/|T|$,
proving \eqref{eq:conductor-identity}.

For an unramified linear character $\nu$, the four factors
in \eqref{eq:sharp-definition} contribute powers of
$\nu(\sigma)$ with exponents
\[
 -a_E(V)-d_E\dim V,\quad
 (d_E+1)\dim V,\quad \dim V^T,\quad -2\dim V^I.
\]
They sum to zero by the conductor identity.  This
proves invariance of $\tau_E^\sharp$; applying it
also to $\psi_2\chi$ and $\nu^2$ proves the
assertion for $q^\sharp$.
\end{proof}

\begin{lemma}[The correction boundary]\label{lem:sharp-c}
The quotient of \eqref{eq:sharp-ratio} by the usual
BBH ratio satisfies
\begin{equation}\label{eq:sharp-c}
               \delta_{p,\Gamma}(q^\sharp/q')=-c_{M/E}.
\end{equation}
\end{lemma}
\begin{proof}
Write $(1-\psit)u=u/(u\circ\psi_2)$ for
multiplicative character functions.  One has
\[
 y_1(\chi)=(-1)^{\dim V_\chi^I}
                              \Det_\chi(\lambda_I)^{-1}.
\]
The dimensions of $I$-invariants are preserved by
$\psi_2$, so the signs cancel.  Hence
\begin{equation}\label{eq:sharp-quotient}
 \frac{q^\sharp}{q'}=(1-\psit)
       \left(\Det(\rec_E(c_{E,1}))\Det(v_T)\Det(\lambda_I)\right).
\end{equation}

In this identity each of the three Adams transforms
is its square.  For a genuine group element this
is the determinant identity for squared eigenvalues.
For $v_T$, restrict a representation to the abelian
subgroup $\langle T,\sigma\rangle$.  On a character
weight, $v_T$ acts by the value of $\sigma$ if the
weight is $T$-trivial and by one otherwise.
Squaring the character preserves $T$-triviality
because $|T|$ is odd, and squares the former value.
Thus
\[
                  \psit\Det(v_T)=\Det(v_T)^2.
\]
For $\lambda_I$, an irreducible either has no
$I$-invariants, giving value one, or factors through
the cyclic unramified quotient and is linear;
its Adams transform likewise squares the value.
Therefore \eqref{eq:sharp-quotient} is the product
of two determinants of integral units and
$\Det(\lambda_I)^{-1}$.  The boundary of the two integral unit determinants is zero,
which proves \eqref{eq:sharp-c}.
\end{proof}

\begin{proposition}[A representative for the tame model]
\label{prop:tame-representative}
There is a rational central tuple $f$ such that
\begin{equation}\label{eq:tame-actual}
           a_{M/E}-c_{M/E}=\delta_{p,\Gamma}(f).
\end{equation}
All its coordinates are units, and
\begin{equation}\label{eq:tame-twist}
      f(\chi\nu)=f(\chi)
                 \quad\text{for every unramified linear character }\nu.
\end{equation}
\end{proposition}
\begin{proof}
Put
\[
 F_I(\chi)=\Nm_{E/\Q_p}\Det_\chi(r_I(\alpha)).
\]
Since $\alpha$ is $C_n$-fixed, the coefficient action
of $\sigma$ on $r_I$ is label conjugation, while
an element $g\in I$ multiplies its determinant by
$\Det(g)$.  The nontrivial faithful action of $T$
on $P=C_p$ gives $[I,I]=P$.  Since $T\times C_n$
is abelian,
\[
                    \Gamma^{\ab}=T\times C_n.
\]
Thus the reduced inertia determinant cocycle is
the homomorphism $h_T:\Omega_E\to T$ obtained
by projecting this abelianization.  Write
$h_{T,E}:E^\times\to T$ for its reciprocity version.  The cocycle of
$F_I$ is $\operatorname{cor}h_T$.

Every irreducible of $\Gamma$ is monomial.
Indeed, if $Q=T\times C_n$ and
$A=\ker(Q\to\Aut(P))$, the $P$-trivial
irreducibles are the linear characters of $Q$;
every other irreducible is induced from a linear
character of $P\times A$.  The stabilizer of each
nontrivial $P$-character is exactly $A$.
Lemma~\ref{lem:gauss-covariance} applies.  The
modification factors in \eqref{eq:sharp-definition}
are rational group-algebra determinants, so its
covariance holds for $q^\sharp$ as well.  On
inertia of $\Q_p$, reciprocity gives
\[
          (\operatorname{cor}h_T)(\omega)
                        =h_{T,E}(\kappa(\omega)^{-1}).
\]
Since $\rec_E(\kappa(\omega))$ lies in inertia,
the Gauss factor has the inverse determinant
cocycle there.  Therefore $F_Iq^\sharp$ has an
unramified $T$-valued determinant cocycle.

Construct the trace-one normal integral resolvent
$U_T$ of the unramified $T$-Galois algebra by
\eqref{eq:auxiliary-U}, with $d\in T$ equal to that
Frobenius value, and define
\begin{equation}\label{eq:tame-f}
                   f=F_Iq^\sharp/\Det(U_T).
\end{equation}
The entire cocycle cancels, proving
$\Omega_{\Q_p}$-equivariance of $f$.  Both
resolvent factors are supported on $I$, and
Lemma~\ref{lem:conductor} makes $q^\sharp$
twist invariant.  This proves \eqref{eq:tame-twist}.

The factorization \eqref{eq:tame-resolvent-factor}
and the reasoning for \eqref{eq:V-unramified}
show that the absolute norm of its $U_C$ factor
is a determinant of an integral unit over a
finite unramified coefficient field.  The same
is true of $U_T$.  Apply
\eqref{eq:actual-comparison}; remove these
two factors, the base scalar, and Breuning's
separate term after $j^t$.  Lemma
\ref{lem:sharp-c} gives
\[
       j^t(a_{M/E}-c_{M/E})=j^t\delta_{p,\Gamma}(f).
\]
Both sides are rational, so Taylor injectivity proves
\eqref{eq:tame-actual}.
The class $a_{M/E}$ is torsion by the realization
argument after Proposition~\ref{ext:bbh}.
The element $\lambda_I$ has finite order, so
$c_{M/E}$ is torsion as well.  Consequently
$\delta(f)$ is torsion; the reduced-norm
valuation description of relative $K_0$ makes
each $f(\chi)$ a local unit.
\end{proof}

\section{The class for tame hyperelementary groups}
\label{sec:tame-vanishing}

\begin{theorem}\label{thm:tame-hyperelementary}
In the remaining tame hyperelementary case
\eqref{eq:tame-hyperelementary}, one has $x(F/E)=0$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:tame-cover} and deflation it
suffices to prove the assertion for the split
cover $M/E$.  Write $Q=T\times C_n$,
$A=\ker(Q\to\Aut(P))$, and
\[
               H=P\times A,\qquad b=|Q/A|.
\]
The group $A$ is central, and $A\cap T=1$
because $T$ acts faithfully on $P$.  Hence it
embeds in the cyclic unramified quotient
$\Gamma/I$, so it is cyclic and unramified.
The group $H$ is abelian.  The integer $b$ is
odd and prime to $p$, indeed $b\mid p-1$.
Every wild irreducible has the form
\begin{equation}\label{eq:wild-character}
  \chi_{\lambda,\eta}=\Ind_H^\Gamma(\lambda\otimes\eta),
       \quad\lambda\in P^\vee\setminus\{1\},
       \quad\eta\in A^\vee,
       \qquad\chi_{\lambda,\eta}(1)=b.
\end{equation}

We first normalize the $P$-trivial coordinates
of the representative in Proposition
\ref{prop:tame-representative}.  Deflation of
$a_{M/E}$ to $\Gamma/P=Q$ is zero because
the quotient extension is tame.  Deflation of
$c_{M/E}$ is zero as a relative class too:
$e_I$ becomes $e_T$, and the resulting
$1-e_T+\sigma^{-1}e_T$ is a $\Z_p[Q]$-unit.
Thus the restriction of $f$ to characters of
$Q$ is $\Det(u_Q)$ for a unit
$u_Q\in\Z_p[Q]^\times$.  Its values depend
only on the restriction of a character to $T$
by \eqref{eq:tame-twist}.  Map $u_Q$ through
the quotient $Q=T\times C_n\to T$ to obtain
$u_T\in\Z_p[T]^\times$.  Its determinant,
viewed in $\Gamma$, agrees with $f$ on all
$P$-trivial irreducibles.  Divide $f$ by this
determinant.  This changes neither its relative
class nor its twist invariance, since an
unramified linear character is trivial on $T$.
We may therefore assume
\begin{equation}\label{eq:tame-normalization}
        f(\chi)=1\quad\text{for every $P$-trivial irreducible.}
\end{equation}

By Corollary~\ref{cor:abelian} and local
functoriality, $\Res_H^\Gamma x(M/E)=0$.
For the character \eqref{eq:wild-character},
restriction to $H$ is the sum of its $b$
conjugate inducing characters.  Inducing each
back gives the same $\chi$.  For a $P$-trivial
character, the analogous induction is a sum
of $b$ characters of $Q$, on which $f=1$.
Thus on every irreducible,
\[
                  \Ind_H^\Gamma\Res_H^\Gamma f=f^b.
\]
Since $\cl(c_{M/E})=0$, equation
\eqref{eq:tame-actual} identifies
$x(M/E)=\cl\delta(f)$.  It follows that
\begin{equation}\label{eq:b-annihilator}
                           b\,x(M/E)=0.
\end{equation}

Now choose $\omega_p$ in local inertia acting
by inversion on $\mu_p$ and fixing every
root of unity of order prime to $p$.
Such an element exists from the action of
inertia on $\Q_p(\zeta_p)$; all prime-to-$p$
roots lie in the maximal unramified extension.
For \eqref{eq:wild-character},
\[
 \chi^{\omega_p}=\Ind_H^\Gamma(\lambda^{-1}\otimes\eta),
 \qquad
 \bar\chi=\Ind_H^\Gamma(\lambda^{-1}\otimes\eta^{-1}).
\]
Because $A$ embeds in the cyclic unramified
quotient, $\eta^{-2}$ extends to an
unramified linear character $\nu$ of $\Gamma$.
Thus $\bar\chi=\chi^{\omega_p}\nu$.
Rationality and twist invariance give
\begin{equation}\label{eq:partial-inversion}
              f(\bar\chi)=f(\chi^{\omega_p})
                                      =\omega_p(f(\chi)).
\end{equation}
Inertia acts trivially on residue fields.
As $f(\chi)$ is a unit, its quotient by
$f(\bar\chi)$ has residue one.  The
$P$-trivial coordinates are already one by
\eqref{eq:tame-normalization}.  Hence
$f/f^*$ is a principal central tuple.

By Lemmas~\ref{lem:selfdual} and
\ref{lem:pro-p}, its class is
\[
                 x(M/E)-x(M/E)^*=2x(M/E),
\]
and is $p$-primary.  It is killed by $b$
from \eqref{eq:b-annihilator}; since $(b,p)=1$
it is zero.  Finally $b$ is odd, so $2x=0$
and $bx=0$ together give $x=0$.  Deflation
proves the theorem for the original extension.
\end{proof}

\section{Integral detection and global freeness}
\label{sec:conclusion}

\begin{theorem}\label{thm:all-local}
For every odd-degree weakly ramified Galois
extension $F/E$ of local fields,
\[                         \cl(a_{F/E})=0. \]
\end{theorem}
\begin{proof}
Let $D=\Gal(F/E)$.  For every hyperelementary
subgroup $H$ of $D$, the extension $F/F^H$
is weakly ramified: its lower ramification
groups are intersections with those of $D$.
If its wild inertia is trivial it is covered
by the tame theorem.  Otherwise
Lemma~\ref{lem:hyperelementary-structure}
reduces it to Theorem~\ref{thm:purewild},
Corollary~\ref{cor:abelian}, or
Theorem~\ref{thm:tame-hyperelementary}.
Every such local class vanishes.  By
Lemma~\ref{lem:local-functoriality} this says
that every hyperelementary restriction of
$x(F/E)$ is zero.  Swan's integral all-primes
theorem, Theorem~\ref{ext:swan},
implies $x(F/E)=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The local decomposition of Proposition~\ref{ext:bbh}(iii) and
Theorem~\ref{thm:all-local} give
\[
 [\Acal_{L/K}]=\cl(a_{L/K})
       =\sum_p\sum_{v\mid p}\Ind_{G_w}^G
                                \cl(a_{L_w/K_v})=0.
\]
Odd-order cancellation, equivalently
\cite[Lemma 9.8]{BBH}, makes the projective
$\Z[G]$-module $\Acal_{L/K}$ free.
Its $\Z$-rank is $[L:\Q]=|G|[K:\Q]$;
hence its free $\Z[G]$-rank is $[K:\Q]$.
\end{proof}

\end{document}